\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,mathtools,enumitem}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Which expansion histories can irrotational dust produce at vanishing shear?}}
\date{December 29, 2026}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\vol}{vol}
\DeclareMathOperator{\diam}{diam}
\newcommand{\loc}{\mathrm{loc}}
\newcommand{\s}{\sigma}
\newcommand{\cP}{\mathcal P}
\title[Expansion histories at vanishing shear]{Which expansion histories can irrotational dust produce at vanishing shear?}
\makeatletter
\@ifclassloaded{amsart}{%
  \author{Ian D'Ambrosio}
  \let\nth@setauthors\@setauthors
  \def\@setauthors{\nth@setauthors
    {\par\nobreak\smallskip\centering\normalfont\small Nth Research Collective\par}}
}{%
  \author{Ian D'Ambrosio\\ Nth Research Collective}
}
\AtBeginDocument{\@ifpackageloaded{hyperref}{\hypersetup{pdfauthor={Ian D'Ambrosio}}}{}}
\makeatother
\begin{document}
\begin{abstract}
We classify expansion histories along sequences of smooth irrotational Einstein dust solutions
on closed connected slices with zero cosmological constant.
We assume that the spacetime integral of squared shear per unit initial
volume tends to zero on each compact time interval.
We sample expansion histories by initial volume. The limiting laws are
single Friedmann histories and arbitrary mixtures of Friedmann histories
of nonpositive curvature. Every law of this form occurs with strictly
positive density along the sequence. We need no bounds on spatial curvature,
diameter or injectivity radius. A mixture of distinct histories
requires the initial diameters to tend to infinity.
One flat vacuum spacetime already answers Goel's duration question
(2026): the volume scale factor can accelerate for infinitely many
e-folds as the acceleration tends to zero.
For each finite duration we construct a future complete
example with positive density. A fixed negative upper bound on the
deceleration parameter, however, bounds the number of e-folds.
\end{abstract}
\maketitle

\section{The classification}
Shear measures how differently a small ball of dust stretches in different
directions. If shear vanishes, the momentum constraint forces the expansion
rate to agree at all points of a connected slice. What remains of that
conclusion when shear tends to zero?

Consider two equally likely histories with local length scales $1$ and $1+t$
on $(-1,1)$. Their mean volume is $(1+(1+t)^3)/2$, not the cube of their
mean length. Both scales are affine, yet the cube root of the mean volume
is strictly convex. Indeed, for $u=1+t$ its second derivative is
$2^{2/3}u/(1+u^3)^{5/3}$. Theorem~\ref{main} realizes this mixture as a
limit on connected slices. Replacing either history by a distinct
positive-curvature Friedmann history makes the mixture impossible.

The acceleration here concerns the total volume of a slice. In the long
cycles of Section~7, most pairs of dust lines sampled by initial volume
cannot exchange signals over the chosen interval. This is not the acceleration an
observer measures from light signals.

The averaging effect is known. In Buchert's equations \cite{Buc},
variance of the expansion contributes positively to acceleration.
See Nambu and Tanimoto \cite{NT}, R\"as\"anen \cite{Ra}, Kai, Kozaki,
Nakao, Nambu and Yoo \cite{Kai}, and Chuang, Gu and Hwang \cite{CGH}.
Ishibashi and Wald \cite{IW} give examples with disconnected dust
regions and with a choice of slices in flat spacetime.
Maeda \cite[Appendix A.2(b,c)]{Maeda} reports acceleration on connected
compact slices, with some checks based on numerics.
Goel \cite[Theorem~5(2)]{Goel} gives accelerating initial data with
positive density on a three-torus and reports a numerical evolution.

On a closed connected slice with nonnegative spatial Ricci curvature,
Goel \cite[Theorem~2]{Goel} rules out volume acceleration for dust
of nonnegative mean density and zero cosmological constant.
Under the same curvature assumption, Maeda's identity
\cite[(5.3)]{Maeda} gives $6\operatorname{Var}(h)\le
\langle |\s|^2\rangle$. Here $h$ is one third of the expansion,
and the average and variance use the slice volume.
Thus small shear already controls the variance in this case.
We impose no lower bound on spatial Ricci curvature.
Our question is which distributions of local histories can actually
arise as shear tends to zero on connected closed slices.

Wiltshire \cite{Wilt} solves averaged equations for two regions,
voids and walls. We ask which mixtures arise from exact solutions
of the dust equations. Green and Wald \cite{GW} study metrics close
to a background metric. Here even the manifolds can vary. We take
limits of probability laws, not of metrics.

\subsection{Sampling a history}
Fix a bounded open interval $I=(-a,b)$ containing zero. Use $8\pi G=c=1$.
On $I\times M$, with $M$ a closed connected three-manifold, consider smooth solutions
\[
 \mathbf g=-dt^2+g_t,\qquad G_{\mathbf g}=\rho\,dt^2,\qquad \rho\ge0.
\]
Here $G$ is the Einstein tensor. The dust velocity $\partial_t$ remains
part of the data even in vacuum. Write
\[
 B=\tfrac12g_t^{-1}\dot g_t=h\,\mathrm{Id}+\s,\qquad
 \tr\s=0,\qquad \dot\rho=-3h\rho .
\]
Choose the initial point by normalized volume. Follow its dust worldline
and record the cube root $y$ of the local volume ratio, the expansion rate
$h$ and the density $\rho$. Thus
\[
 d\mu_t=\frac{d\vol_{g_t}}{\vol_{g_0}M},\quad \mu=\mu_0,\quad
 d\mu_t=y^3d\mu,\quad V(t)=\int_M y^3d\mu,\quad A=V^{1/3}.
\]
Only the initial measure is normalized to have mass one. Allow $M$ to vary
along a sequence. We say that the shear vanishes in the limit if
\begin{equation}\label{small}
 \int_J\int_M |\s|_{g_t}^2\,d\mu_t\,dt\longrightarrow0
 \qquad\text{for every compact interval }J\subset I.
\end{equation}

For $p=(H,m)$ with $m\ge0$, define the Friedmann scale by
\begin{equation}\label{ode}
 b_p''=-m/b_p^2,\qquad b_p(0)=1,\qquad b_p'(0)=H.
\end{equation}
The first integral $(b_p')^2=2m/b_p-k_p$ follows by differentiation,
where $k_p=2m-H^2$ is the initial sectional curvature of the Friedmann model.
Let $\cP_I$ consist of those parameters for which $b_p$ exists and stays
positive throughout $I$. The parameter law of a dust solution is the law
of $(h(0),\rho(0)/6)$ under $\mu$.

\begin{theorem}[Classification]\label{main}
Every sequence satisfying \eqref{small} has a subsequence whose parameter
laws converge weakly. The possible limits are exactly
\begin{enumerate}[label=\textup{(\roman*)}]
\item point masses on $\cP_I$,
\item all probability measures on $\cP_I\cap\{k_p\le0\}$.
\end{enumerate}
If $\diam(M,g_0)$ stays bounded, every limit is a point mass.
Along any subsequence with limiting law $\nu$,
\begin{equation}\label{law}
 V(t)\longrightarrow V_\nu(t)=\int b_p(t)^3\,d\nu(p)
 \quad\text{in } C^1_{\loc}(I)\text{ and }W^{2,1}_{\loc}(I).
\end{equation}
The laws of $(y,h,\rho)$ under $\mu$ converge weakly on the space of
continuous paths with the topology of locally uniform convergence.
The limiting path is $(b_p,b_p'/b_p,6m/b_p^3)$ with $p\sim\nu$.
Every listed law has a realization with $\rho>0$, with shear tending to zero
uniformly on each compact time interval and with $C^2_{\loc}(I)$ convergence
in \eqref{law}.
\end{theorem}

This is compactness of scalar histories, not of metrics. The proof first
compares each worldline with its own Friedmann model. The difficult question
is which models can coexist. We use the momentum constraint to control
spatial variation after smoothing. A time integral in the Bochner formula
lets us do this without a spatial Ricci bound. At each fixed radius,
\eqref{localrate} bounds the mean squared differences of initial expansion
and density parameters by a constant times the integrated squared shear.
For a mixture of distinct models the diameters must therefore diverge.
Section~5 rules this out if the limit gives positive mass to $k_p>0$.
Conversely, long covers give room to vary the
model slowly when its curvature is negative. Approximation includes the
flat boundary. Sections~6 and~7 construct the initial data and control
their evolution on the prescribed interval. Section~8 gives a test on
five volume measurements and the acceleration examples. To obtain future
completeness as well, Section~9 starts instead with a different slicing
of Milne spacetime and adds a small amount of dust.

\section{One Friedmann model per worldline}
Fix a compact interval $J\subset I$ containing zero in its interior.
Constants $C_J$ can change between estimates and depend only on $I,J$.
For each initial point let $p=(H,m)=(h(0),\rho(0)/6)$. The volume
derivative and mass conservation give $y'=hy$ and $\rho y^3=6m$.
Since $\mathrm{Ric}_{\mathbf g}(\partial_t,\partial_t)=\rho/2$
equals $-\partial_t\tr B-\tr(B^2)$, we obtain
\begin{equation}\label{ray}
 h'=-h^2-\rho/6-|\s|^2/3,\qquad
 y''=-m/y^2-y|\s|^2/3 .
\end{equation}
Here and below a prime along the dust denotes proper time differentiation.

\subsection{Bounds from the lifetime}
The tangent line to the positive concave function $y$ at $t$ stays
positive throughout $I$. Testing it towards each endpoint gives
\[
 -1/(b-t)\le h(t)\le 1/(a+t).
\]
Integration from zero bounds $y$ above and away from zero on $J$.
Integration of \eqref{ray} bounds $\int_J(m/y^3+|\s|^2/3)\,dt$ by
the drop in $h$. Thus on every worldline
\begin{equation}\label{interior}
 y+y^{-1}+|h|+m+\rho+\int_J |\s|^2\,dt\le C_J .
\end{equation}
In particular $\mu_t$ and $\mu$ are uniformly comparable there.
For any fixed nonzero spatial vector $X$ we also have
$|\partial_t\log |X|_{g_t}|\le |h|+|\s|$. Integration and Cauchy--Schwarz
in \eqref{interior} give a constant $D=D(J,I)\ge1$ such that
\begin{equation}\label{metric}
 D^{-1}|X|_{g_0}\le |X|_{g_t}\le D|X|_{g_0}\qquad(t\in J).
\end{equation}
The same argument applies to any positive solution of \eqref{ode} on $I$,
with shear zero. Hence $\cP_I$ is compact. Indeed its parameters are
bounded, and a convergent sequence of them has scales bounded in $C^2(J)$
and bounded away from zero. A diagonal $C^1$ limit on compact intervals
solves the integral form of \eqref{ode} on all of $I$. Uniqueness and the
equation then give continuity of $p\mapsto b_p$ in $C^2(J)$.

\subsection{The cost of replacing the worldline}
We must still show that the comparison scale exists throughout $I$.
While it stays positive, $z=b_p-y$ satisfies
\[
 z(0)=z'(0)=0,\qquad z''=qz+f,\qquad
 q=\frac{m(b_p+y)}{b_p^2y^2},\qquad f=\frac{y|\s|^2}{3}.
\]
Both coefficients are nonnegative. On either ray from zero use outward
time $u=|t|$. Twice integrating gives $z=Kz+F$, where
\[
 Kw(u)=\int_0^u (u-v)q(v)w(v)\,dv,\qquad
 F(u)=\int_0^u(u-v)f(v)\,dv
\]
in outward coordinates. On any compact common segment $[0,T]$,
$\|K^n\|_\infty\le (T^2\|q\|_\infty)^n/n!$ by integration over the
ordered simplex. Thus $z=\sum_{n\ge0}K^nF\ge0$. An interior endpoint
of the Friedmann solution is impossible. There $b_p\ge y$ keeps the
acceleration bounded, so both $b_p$ and $b_p'$ extend with $b_p>0$.
This proves $p\in\cP_I$ even before taking limits.

Put $e(x)=\int_J |\s(t,x)|^2\,dt$. Now $q\le C_J$ and
$\int_J f\,dt\le C_J e(x)$. Gronwall's inequality for $(z,z')$
on each ray, followed by the equation for $z''$, gives
\[
 \|z\|_{C^1(J)}+\|z''\|_{L^1(J)}\le C_J e(x).
\]
The maps $h=y'/y$ and $\rho=6m/y^3$ have bounded derivatives in their
arguments on the ranges in \eqref{interior}. Also
$(y^3)''=6y(y')^2+3y^2y''$. In the last term use
$y^2y''-b_p^2 b_p''=-y^3|\s|^2/3$. We conclude that
\begin{align*}
 &\|(y,h,\rho)-(b_p,b_p'/b_p,6m/b_p^3)\|_{C^0(J)}\\
 &\quad +\|y^3-b_p^3\|_{C^1(J)}+\|(y^3-b_p^3)''\|_{L^1(J)}
 \le C_J e(x).
\end{align*}
The mean of $e$ under $\mu$ tends to zero by \eqref{small} and
\eqref{interior}.

\subsection{Passing to laws}
Probability measures on the compact parameter set are weakly sequentially
compact. Suppose the parameter laws tend to $\nu$. The model path laws
then converge by continuity. The actual and model paths share an initial
point in our comparison, so their distance tends to zero in probability
on each $J$. This holds also for the locally uniform metric: sum the
uniform distances truncated at one over a compact exhaustion with weights
$2^{-j}$, $j\ge1$, and first discard the tail. Testing against bounded
Lipschitz functions gives the asserted path convergence.

The mean model volumes converge in $C^2(J)$ to $V_\nu$. Indeed the
integrands and their first two derivatives are continuous on $\cP_I\times J$.
Uniform continuity reduces convergence to finitely many times for each
tolerance. Integrating the preceding comparison proves \eqref{law}.
If shear tends to zero uniformly on $J$, the displayed identity for
$y^2y''$ gives uniform convergence of the second derivatives of the
actual volumes to those of $V_\nu$ as well.

\section{Spatial balls from timelike segments}
Write $B_r(x)$ for a $g_0$-ball and $v_r(x)=\mu(B_r(x))$.
We need to compare these masses even if the slices collapse.
The spatial Ricci tensor has no assumed lower bound. Instead we use
the spacetime Ricci tensor, which is nonnegative on timelike vectors.
We work inside $J$ and use the four-volume $d\lambda=dt\,d\mu_t$.
For the general notion of timelike measure contraction, see Cavalletti
and Mondino \cite[Section~3.2]{CM}. We give the smooth argument here
and use it to compare volumes on a single spatial slice.

\subsection{Maximizing segments}
Here are details of existence to specify exactly which segments we use.
Take two events joined by a piecewise smooth future timelike curve.
All such curves have spatial speed at most $D$ in coordinate time
by \eqref{metric}. Within one solution, the exponential map therefore
suffices to compare all competitors on sufficiently short time steps.
Indeed $(p,V)\mapsto(p,\exp_p V)$ has a smooth inverse near the diagonal
on the short branch. The inverse function theorem gives this locally at
each zero vector. Compactness gives uniform neighborhoods, since any
failure of injectivity arbitrarily near zero contradicts local injectivity
at a limiting zero vector. Use a slightly larger slab here.

For the short inverse $V$ put $Q(p,q)=-\mathbf g_p(V,V)$.
If $\gamma$ is the short geodesic on $[0,1]$, differentiation of its
negative energy and integration by parts give
\[
 dQ=2\mathbf g(\dot\gamma(0),\delta p)
       -2\mathbf g(\dot\gamma(1),\delta q).
\]
Along a short timelike competitor starting at $p$, the inverse vector
is initially future timelike by its initial derivative. While this holds,
the reverse Cauchy--Schwarz inequality gives
$d\sqrt Q/dt\ge\sqrt{-\mathbf g(\dot q,\dot q)}$.
Thus the vector stays future timelike and the short geodesic is at least
as long as the competitor.

Subdivide the coordinate time interval finely enough that points on
successive slices within spatial distance $D\Delta t$ admit the short inverse.
Maximize the sum of $\sqrt Q$ over chains of such points with future
causal short links. This is a compact problem with a positive maximum.
The speed restriction is automatic for causal links. A null link cannot
adjoin a timelike link at a maximum. Moving their joint slightly along
the timelike link into its interior increases the null link's $Q$ to
first order by the differential above. The gain in length is of square-root
order and the loss is linear. Recutting this improved curve at the original
times and using short geodesics gives a contradiction. Indeed the modified
links stay in the short branch by continuity. Every recut portion stays
in the inverse neighborhood of its start by the speed bound and the
uniform choice of time step. Unchanged null links remain whole, since the
only joint moved lies between two now timelike links. Thus all links are
timelike. The same variation with arbitrary joint displacement makes
the incoming and outgoing unit tangents agree by stationarity.
This gives a maximizing geodesic and also proves that a maximizing
timelike curve cannot have a corner.

\subsection{Contraction towards an event}
Choose a maximizer measurably for almost every timelike pair, or for
almost every endpoint with one event fixed. To see this, apply Sard's
theorem to the exponential map with its base point retained, or to the
single exponential map for a fixed base point. Discard the critical values.
Cover the regular timelike domain of the chosen time orientation by
countably many inverse charts. The supremum
of their proper lengths, extended by zero outside each image, is Borel.
Choose the first chart attaining this supremum. A maximizer exists by
the preceding argument. Reversal preserves regularity since a Jacobi
field vanishing at both ends reverses to one with the same property.
For a joint selection, Fubini discards a null set of apices at either end.
For each remaining apex partition the selected initial vectors by the
first regular chart of its own exponential map containing the vector.
These pieces are measurable by the branch selection above. When the
apex is the terminal event, use the reversed initial vector, which
depends smoothly on each selected branch.

Fix the initial event and let $T_\theta$ take an endpoint to fraction
$0<\theta<1$ of the proper length along its chosen segment. Then
\begin{equation}\label{contract}
 \lambda(T_\theta E)\ge\theta^4\lambda(E)
\end{equation}
for measurable endpoint sets in the regular selection, in either time
direction. First, two such segments meeting at that fraction must have
equal lengths up to the meeting point by maximality. Splicing gives
another maximizer, hence no corner. Geodesic uniqueness then gives
identical endpoints.

For the Jacobian, use proper time $s$, unit tangent $U$ and a parallel
orthonormal normal frame. There is no interior conjugate point.
Indeed the second variation of length on normal fields vanishing at the
ends is the negative of
\[
 \mathcal I(X,X)=\int (|\nabla_U X|^2-
 \langle R(X,U)U,X\rangle)\,ds .
\]
This follows by twice differentiating the length integrand, commuting
the variation and tangent derivatives and integrating the endpoint term
away. Hence $\mathcal I\ge0$ also for continuous piecewise smooth fields.
A nonzero Jacobi field vanishing at the start and an interior point,
extended by zero, has zero form by integration by parts. Its pairing
with a test field taking its left derivative at the join is strictly
positive, contradicting polarization.

Let $P$ be the normal Jacobi matrix with $P(0)=0$, $P'(0)=\mathrm{Id}$.
The Wronskian $P^*P'-(P')^*P$ vanishes since the curvature operator
is symmetric. Hence $S=P'P^{-1}$ is symmetric and
\[
 (\tr S)'=-\tr(S^2)-\mathrm{Ric}_{\mathbf g}(U,U)
 \le -(\tr S)^2/3,
\]
since $\mathrm{Ric}_{\mathbf g}(U,U)=\rho(dt(U)^2-1/2)\ge0$.
Thus $(\det P)^{1/3}$ is concave and vanishes at zero.
In polar coordinates the angular volume factor is $\det P$, since
varying the unit initial direction gives precisely these Jacobi fields.
Contraction loses at most a factor $\theta^3$ in this density and
multiplies the radial differential by $\theta$. Thus the Jacobian is
$\theta\det P(\theta s)/\det P(s)\ge\theta^4$. Changing variables on
disjoint measurable pieces of inverse charts proves \eqref{contract}.

\subsection{Local doubling}
Choose $K>4D(2+D^2)$ and take $r$ small enough that $[-Kr,r]\subset J$.
Join $(-Kr,x)$ to endpoints in $[0,r]\times B_r(x)$.
A shortest spatial path traversed at constant reference speed in time
$\ell$ has proper length at least $\ell-D^2r^2/\ell$, by \eqref{metric}
and $\sqrt{1-u}\ge1-u$ for $0\le u\le1$. The difference between
coordinate time and proper length on a maximizer is therefore at most
$D^2r/K$. This also bounds the difference on every subsegment by additivity
and nonnegativity. At fraction $K^{-2}$ the elapsed coordinate time is
at most $(2+D^2)r/K$. The speed bound puts the image over $B_{r/2}(x)$.
Since $d\lambda$ is comparable to $dt\,d\mu$, \eqref{contract} gives
\[
 K^{-8}r v_r(x)\le C_J (2+D^2)r v_{r/2}(x)/K .
\]
This proves uniform doubling at small radii without any lower volume bound.

\subsection{Larger balls}
Fix a small mesh $\eta$ for which local doubling applies through radius
$10\eta$. Join centers of a maximal $\eta$-separated set at distances
at most $3\eta$. Assign points to nearest centers, breaking ties by index.
Each cell contains the open half-mesh ball and lies in the mesh ball.
Adjacent cells have comparable masses by inclusion and local doubling.
The degree is bounded: the disjoint half-mesh balls of the neighbors
lie in the $4\eta$-ball and each has mass comparable to that ball.

Subdividing a shortest path into steps of length at most $\eta$ and
taking nearest centers gives a graph path. Thus cells meeting a ball
of radius $R$ are at most $1+2R/\eta$ edges apart, up to rounding up.
Their count and mass ratios are bounded in terms of $J,I,R/\eta$.
For $R\ge4\eta$ the cell containing the center lies in the ball.
Applying the count to the doubled ball proves
$v_{2R}(x)\le C_{I,J,R}v_R(x)$ for every fixed radius.

\subsection{Averaged spatial variation}
For a smooth spatial function $F$ define
\[
 \mathcal E_R(F)=\int_M\frac1{v_R(x)}\int_{B_R(x)}
 |F(x)-F(w)|^2\,d\mu(w)\,d\mu(x).
\]
\begin{lemma}\label{osc}
For every fixed $R>0$,
\[
 \mathcal E_R(F)\le C_{J,R}\left(\int_M |dF|_{g_0}^2\,d\mu
 +\|F\|_\infty^2\int_{J\times M}|\s|^2\,d\lambda\right).
\]
\end{lemma}
\begin{proof}
Extend $F$ constantly along dust lines. We compare its values at two
different times so we can use timelike segments. The only difficulty
is that spatial speed per unit proper time can be large.

Fix $r$ small with $[-(K+1)r,(K+1)r]\subset J$ and
$2(K+1)r\sup |h|\le1/8$, using the uniform bound on $J$.
Choose endpoints independently by normalized $\lambda$ on the cylinders
$\pm[Kr,(K+1)r]\times B_r(x)$, one from each.
The comparison path used for doubling now has spatial length at most $2r$.
Thus the maximizing length $L$ is at least three quarters of the time gap.
The projection stays in $B_{cr}(x)$ for $c=1+2D(K+1)$.
For any nonnegative Borel function $f$ we have
\begin{equation}\label{segment}
 \mathbb E\int_0^L f\,ds\le \frac{C_J}{v_r(x)}
 \int_{J\times B_{cr}(x)} f\,d\lambda .
\end{equation}
Indeed put $s=\theta L$ and bound $L$ by $2(K+1)r$.
For $\theta\ge1/2$ fix the earlier endpoint. By \eqref{contract} the
image density relative to $\lambda$ is at most 16 divided by the later
cylinder mass, which is comparable to $r v_r(x)$. For the other half
fix the later endpoint and reverse the segment.

Write $\gamma=dt/ds$ and let $X$ be the spatial velocity in proper time.
The time geodesic equation and normalization give
\[
 \frac{d}{ds}\gamma^{-1}=\frac{g_t(BX,X)}{\gamma^2},\qquad
 |X|_{g_t}^2=\gamma^2-1.
\]
The coordinate-time average of $\gamma^{-1}$ is at least $3/4$.
If $\int_0^L|\s|\,ds\le1/8$, its variation is at most
$\int_0^L(|h|+|\s|)\,ds\le1/4$. Hence $|X|_{g_0}\le2D$.
The squared endpoint difference is then at most
$4D^2L\int_0^L|dF|_{g_0}^2\,ds$. Otherwise
$1\le64L\int_0^L|\s|^2\,ds$, and we use the bound $4\|F\|_\infty^2$
for the squared difference.

The endpoint projections have densities comparable to $1/v_r(x)$ on
the ball with respect to $\mu$. Thus \eqref{segment} gives
\begin{align*}
 &\frac{1}{v_r(x)^2}\int_{B_r(x)^2}|F(u)-F(w)|^2\,d\mu(u)d\mu(w)\\
 &\qquad\le\frac{C_J r}{v_r(x)}\int_{J\times B_{cr}(x)}
 (|dF|_{g_0}^2+\|F\|_\infty^2|\s|^2)\,d\lambda .
\end{align*}
Integrate in $x$. For $z\in B_{cr}(x)$, doubling gives
$v_r(x)\ge C_J^{-1}v_{cr}(z)$ after decreasing $r$ if necessary.
Thus the integral of the right side satisfies the claimed bound.
On the left, if $w\in B_{r/2}(u)$, every $x\in B_{r/2}(u)$ counts
the pair, with $v_r(x)\le C_J v_{r/2}(u)$. This controls
$\mathcal E_{r/2}(F)$.

For $R\le r/2$ use doubling to compare denominators. Otherwise take
$\eta<r/10$ in the cell construction. For each ordered cell pair
meeting the distance condition choose a shortest graph path, using a
single self-edge for equal cells. Sample independent points from the
normalized cell measures along the path. By telescoping and Cauchy--Schwarz,
the mean squared difference of the ends is bounded by the path length
times the sum of the mean squared edge differences.

For cells of masses $m_i,m_j$ the contribution of the ordered pair to
$\mathcal E_R$ is at most $m_j$ times this endpoint mean, since the
first cell lies in every $R$-ball centered in it. On each edge the two
points are within $5\eta<r/2$. Both cell masses and the mass of the
$r/2$-ball at the first point are comparable to $m_j$ by the cell bounds.
Thus $m_j$ times the edge mean is controlled by the corresponding
cell-pair integral in $\mathcal E_{r/2}$. Each edge occurs a bounded
number of times by the degree and path length bounds. Summation proves
the lemma.
\end{proof}

\section{Smoothing the expansion rate}
The momentum constraint controls a derivative of $h$ by a derivative
of the shear. To use only the size of the shear, we move its derivative
onto a test function. This costs two spatial derivatives of a smoothed
function. We obtain them by integrating in time before estimating curvature.
Compare the almost-Schur lemma of De Lellis and Topping
\cite[Theorem~0.1]{DLT}. They control scalar curvature oscillation by
trace-free Ricci curvature under a nonnegative Ricci assumption.
Here the tensor is the second fundamental form, and we have no such
sign on the spatial Ricci tensor.

Use spatial derivatives and norms for $g_t$ unless indicated otherwise.
Write $\Delta=\operatorname{div}\nabla$ and let $\mathrm{Ric}$ denote the
spatial Ricci endomorphism. The equations we need are
\begin{equation}\label{spatial}
 \operatorname{div}\s=2\,dh,\qquad
 \mathrm{Ric}=\left(2k+|\s|^2/3\right)\mathrm{Id}-\s'-3h\s,
 \qquad k=\rho/3-h^2 .
\end{equation}
Indeed the nonspatial Christoffel symbols that can be nonzero are
$\Gamma^0_{ij}=(g_tB)_{ij}$ and $\Gamma^i_{0j}=B^i_j$ and their symmetric
partners. Substitution gives the mixed spacetime Ricci components
$\operatorname{div} B-d\tr B=0$. Raising one spatial index gives the
spatial block $\mathrm{Ric}+B'+3hB=(\rho/2)\mathrm{Id}$.
Now use \eqref{ray}. In particular $k(0)=k_p$.

\subsection{An estimate for the resolvent}
Fix $s>0$. Write $u=R_t^s f=(1-s\Delta)^{-1}f$ on each slice.
The positive coercive form $\int(u^2+s|du|^2)d\mu_t$ gives existence
and uniqueness by minimization, with smoothness by elliptic regularity.
On each individual solution the operators $1-s\Delta:H^2\to L^2$
vary smoothly in the fixed initial norms. The inverse identity gives
smooth dependence of their inverses, also at higher Sobolev orders.
We use no uniform elliptic regularity constant.

\begin{lemma}\label{regularity}
Suppose smooth $f$ are uniformly bounded on $J\times M$ and
$\int_{J\times M}|f'|^2d\lambda$ stays bounded. Then
\[
 \int_{J\times M} (|du|^2+|u'|^2+|du'|^2)\,d\lambda\le C.
\]
On each compact subinterval $J_0$ of the interior of $J$,
\begin{align*}
 \int_{J_0\times M} (|\nabla^2 u|^2+|du|^4)\,d\lambda &\le C_{J_0},\\
 \int_{J_0\times M}|\s|^2|du|^2\,d\lambda &\longrightarrow0
 \quad\text{under \eqref{small}}.
\end{align*}
The constants can depend on $I,J,s$ and the stated data bounds.
The conclusions hold for each fixed positive number of iterations of $R_t^s$.
\end{lemma}
\begin{proof}
The maximum principle bounds $u$ between the extrema of $f$.
Thus $\Delta u=(u-f)/s$ is bounded. Testing with $u$ bounds the
slice integral of $|du|^2$. Differentiate the weak equation at a fixed
test function $\phi$. Since $(g_t^{-1})'=-2Bg_t^{-1}$ and
$d\mu_t'=3h\,d\mu_t$ (the derivative acts on the measure),
\begin{align*}
 \int_M (u'\phi+s\langle du',d\phi\rangle)\,d\mu_t
 &=\int_M (f'+3h(f-u))\phi\,d\mu_t\\
 &\quad+s\int_M\langle(2\s-h\mathrm{Id})\nabla u,\nabla\phi\rangle\,d\mu_t .
\end{align*}
Test with $u'$ and integrate in time. Cauchy's inequality gives
\begin{equation}\label{uprime}
 \int_{J\times M}(|u'|^2+|du'|^2)\,d\lambda
 \le C\left(1+\int_{J\times M}|\s|^2|du|^2\,d\lambda\right).
\end{equation}
To absorb the last integral, take the time supremum in the fixed metric.
At each spatial point set $X=\int_J|du|_{g_0}^2dt$ and
$Y=\int_J|du'|_{g_0}^2dt$. Starting at a time below or at the mean gives
\begin{equation}\label{supgrad}
 \sup_J|du|_{g_0}^2\le X/|J|+2\sqrt{XY}.
\end{equation}
Recall $e=\int_J|\s|^2dt\le C_J$. By \eqref{metric} the last integral
in \eqref{uprime} is at most $C\int e(X/|J|+2\sqrt{XY})d\mu$.
This is bounded by $C_\epsilon\int Xd\mu+\epsilon\int Yd\mu$ for
every $\epsilon>0$. Choose $\epsilon$ small enough to absorb the second
term. This proves the full-interval bound and permits iteration.

Let $\zeta$ be a smooth nonnegative cutoff supported inside $J$ and
equal to one on $J_0$. Set $U=\nabla u$. Integrating the Bochner identity
on the closed slices gives
\[
 \int\zeta |\nabla^2u|^2d\lambda=
 \int\zeta\big((\Delta u)^2-\langle\mathrm{Ric}\,U,U\rangle\big)d\lambda .
\]
The term with $\s'$ in \eqref{spatial} need not be bounded at any chosen
time. Write its contraction as $du(\s' U)$. Integration by parts gives
\begin{align*}
 \int\zeta\,du((\s'+3h\s)U)d\lambda
 =-\int\big[\zeta' du(\s U)+\zeta\{du'(\s U)+du(\s U')\}\big]d\lambda .
\end{align*}
Here $U'=\nabla u'-2BU$. The absolute value is at most a constant times
the integral of $(1+|\s|^2)|du|^2+|\s||du||du'|$, already bounded.
The scalar $k$ is bounded by \eqref{interior}. This proves the Hessian estimate.

Integrating $\operatorname{div}(u|du|^2U)$ on a slice and using
$|\Delta u|\le\sqrt3|\nabla^2u|$ yields
$\|du\|_4^2\le(2+\sqrt3)\|u\|_\infty\|\nabla^2u\|_2$.
Square and integrate this estimate on $J_0$. With $X,Y$ now restricted
to $J_0$, we have bounded $L^2(d\mu)$ norm for $X$ and bounded $L^1(d\mu)$
norm for $Y$. Thus \eqref{supgrad} on $J_0$ bounds the squared supremum
in $L^{4/3}(d\mu)$. Under \eqref{small}, $e$ tends to zero in $L^1$
and is uniformly bounded, so it tends to zero in $L^4$. Pairing these
two functions proves the last assertion about shear.
\end{proof}

\subsection{Which quantities vary slowly?}
For a time-independent function $F$ put
\[
 D_t^s(F)=\min_{v\in H^1(M)}\int_M((v-F)^2+s|dv|^2)\,d\mu_t
 =\int_M F(F-R_t^s F)\,d\mu_t .
\]
The Euler equation and testing with the minimizer give the equality.
For fixed $s$ these minima are comparable to $D_0^1(F)$ uniformly on
$J$ by \eqref{metric} and \eqref{interior}. Call a sequence of bounded
labels $F$ slowly varying if $D_0^1(F)\to0$.
Fixed Lipschitz functions of finitely many slowly varying labels have
the same property: use the function of their minimizers as a competitor
and apply the Sobolev chain rule.

We obtain a bound even at nonzero shear. Put
$E=\int_{J\times M}|\s|^2d\lambda$, with zero interior to $J$.
For each fixed radius $R$ we claim
\begin{equation}\label{localrate}
 \mathcal E_R(H)+\mathcal E_R(m)\le C_{I,J,R} E .
\end{equation}
The idea is to measure the expansion twice. Its initial value gives
$H$, and its change over a short fixed time detects $m$.

Write $N_t(F)=\sqrt{D_t^1(F)}$, $N=N_0$ and $M_*=N(H)+N(m)$.
Each $N_t$ is a seminorm, since the minimum
is a nonnegative quadratic form. For a Lipschitz function $a$ on a
rectangle containing the ranges of $H,m$, the same competitor gives
$N(a(H,m))\le\operatorname{Lip}(a)M_*$. The minimizers stay in the
rectangle by the maximum principle.

For a fixed smooth label $F$ set $u=R_t^1F$. On a fixed closed interval
$J_0$ inside $J$ with zero in its interior we have
\[
 \int_{J_0\times M}|\nabla^2u|^2d\lambda\le C N(F)^2 .
\]
Indeed the minimum bounds the slice integral of $|du|^2+(\Delta u)^2$
by $CN(F)^2$. Since $F'=0$, this replaces the constant one in
\eqref{uprime} by $N(F)^2$. The absorption using \eqref{supgrad}
and the integrated Bochner estimate then give the displayed bound.
Two integrations by parts and \eqref{spatial} give
\[
 \int_M h(t)(F-u)\,d\mu_t
 =\int_M\langle dh(t),du\rangle\,d\mu_t
 =-\tfrac12\int_M\s:\nabla^2u\,d\mu_t .
\]
The integral of the absolute value over $J_0$ is at most $C\sqrt E N(F)$.

Write $G_t=b_p'(t)/b_p(t)$. For short times the scalar equation is
smooth on the whole parameter rectangle, with $b_p\ge1/2$.
Taylor expansion, also for the parameter derivatives, gives
$G_\delta=H-\delta(H^2+m)+O(\delta^2)$ in Lipschitz norm.
Hence $\delta N(m)\le N(G_\delta)+(1+C\delta)N(H)+C\delta^2 M_*$.
Fix $\delta>0$ small enough to absorb the last term after adding
$\delta N(H)$. Thus $M_*\le C_\delta(N(G_0)+N(G_\delta))$.

For $s=0,\delta$ freeze $F=G_s$ and take $[s,s+r]\subset J_0$
within these short times. There $N_t(F-h(t))\le C(rM_*+\sqrt E)$.
Indeed $G_t-G_s$ has Lipschitz constant at most $Cr$ in the parameters.
Section~2 bounds $|G_t-h(t)|$ by $Ce$, with $e$ uniformly bounded and
$\int e\,d\mu\le CE$. Use $N_t\le\|\cdot\|_{L^2(d\mu_t)}$ for this error.
Replacing $h(t)$ by $F$ in the momentum identity costs at most
$N_t(F-h(t))N_t(F)$ by polarization and Cauchy's inequality.
The new left side is $N_t(F)^2$. Integrating and using comparability gives
\[
 rN(F)^2\le C\big(\sqrt E+r(rM_*+\sqrt E)\big)N(F).
\]
Divide by $rN(F)$ when nonzero. Adding the two bounds gives
$M_*\le C_\delta'((1+1/r)\sqrt E+rM_*)$ with $C_\delta'$ independent of $r$.
Now fix $r$ so that $C_\delta'r<1/2$. This gives $M_*^2\le CE$.

For $F=H,m,k_p$ we now have $N(F)^2\le CE$. Apply Lemma~\ref{osc}
to $R_0^1F$, whose squared gradient integral is at most $CE$ and whose
supremum is bounded. Replacing the minimizer by $F$ costs $O_R(E)$ in squared error
in both variables: the second marginal has bounded density because
$v_R(x)$ and $v_R(w)$ are comparable when $w\in B_R(x)$.
This proves \eqref{localrate}. Under \eqref{small} all three labels are
slowly varying. If the initial diameters stay bounded, choose $R$ larger than that bound.
Then $\mathcal E_R$ is twice the variance. Both parameter variances vanish,
so every weak limit on the compact parameter set is a point mass.

\subsection{A limit on local acceleration}
Fix interior times $t_-<t_+$. Let $U_x$ consist of labels at $t_-$
in the causal past of $(t_+,x)$. Follow these same labels at all times.
Set $A_x^3=\int_{U_x} y^3\,d\mu/\mu(U_x)$. Under \eqref{small}, on
every compact interior interval $J$,
\[
 \int_M\int_J (A_x'')_+\,dt\,d\mu(x)\longrightarrow0.
\]
This does not apply to a moving cut of a light cone.

Enlarge $J$ to include zero and both chosen times. Uniform metric
comparison on $J$ bounds causal speeds from above and permits all
sufficiently small spatial speeds in the initial metric. Thus
$B_r(x)\subset U_x\subset B_R(x)$ for fixed $0<r<R$.
By doubling, averaging over $U_x$ costs at most a fixed factor
over averaging nonnegative functions on $B_R(x)$. In the mean over
$x$ and then $z\in U_x$, the quantity
$|p(x)-p(z)|+e(x)+e(z)$ tends to zero by \eqref{localrate},
Cauchy--Schwarz and the second marginal bound above.
Subtracting the equations for $y$ and applying Gronwall bounds the
$C^1(J)$ difference and the $L^1(J)$ difference of second derivatives
by a constant times this quantity. The shear forcing has integral
bounded by $C_J e$ on each path. The same estimate holds for cubes
by the product rule, since $y,y'$ and $\int_J|y''|$ are uniformly bounded.
Average the cubes over $U_x$ and take the cube root. The chain rule
preserves the estimate with the averaged right side since $y$ stays
uniformly away from zero. Now use $y''(t,x)\le0$.
\section{Why positive curvature cannot mix}
We now work on the part of the initial slice where $k_p\ge\kappa>0$.
There, repeated smoothing will flatten a distance function while moving
its values by a bounded amount in mean square. The bound must scale with
the mass of the set on which we measure the change. That set can be
small, and its indicator need not vary slowly.

Fix a smooth nonnegative time cutoff $\zeta$ of integral one supported
inside $J$. Let $f$ be uniformly bounded and $1$-Lipschitz for $g_0$.
Let $0\le w\le1$ vanish outside $\{k_p\ge\kappa\}$. Both inputs are
independent of time. For fixed $s>0$ write $R=R_t^s$ and set
\[
 u_j=R^j f,\quad v_l=R^l w,\quad
 A_{jl}=\int\zeta v_l|du_j|^2d\lambda,\qquad
 P_{jl}=\int\zeta v_l(\Delta u_j)^2d\lambda .
\]
We use $P_{jl}$ only for $j\ge1$. Take $L\ge1$ bounding both $y$ and $y^{-1}$ on $J$
and put $K=\kappa/(2L^2)$.

\begin{lemma}\label{weighted}
For fixed integers $j,l\ge1$, under \eqref{small},
\[
 A_{j-1,l}\ge A_{j,l-1}+2sK A_{jl}+\tfrac{2s}{3}P_{jl}-o(1).
\]
The error need not be uniform in $s$.
\end{lemma}
\begin{proof}
First we control the part of the smoothed weight that reaches low
curvature. Choose a smooth cutoff $b=b(k_p)$ between zero and one,
equal to one above $\kappa$ (including equality) and zero below $\kappa/2$.
Slow variation gives $\|Rb-b\|_{L^2(d\mu_t)}=o(1)$ uniformly on $J$.
The same holds for $R^l$ by $L^2$ contraction. Since $v_l\le R^lb$,
\begin{equation}\label{leak}
 \|v_l(K-2k)_+\|_{L^2(d\lambda)}=o(1).
\end{equation}
Indeed $(ky^2)'=2hy^2|\s|^2/3$ by \eqref{ray}, so
$|ky^2-k_p|\le C_J e$. On the support of $b$ this gives
$(K-2k)_+\le C_J e$. Elsewhere use bounded $k$ and the contraction estimate.

For now use smooth inputs. Write $u=u_j$, $v=v_l$, $G=|du|^2$.
The time derivative of $v$ is controlled only in $L^2$. To differentiate
the weight in time without losing a gradient factor, use
\[
 \Phi(G)=2N(\sqrt{1+G/N}-1),\qquad a=\Phi'(G)=(1+G/N)^{-1/2}
\]
with $N\ge1$. Thus $a\sqrt G\le\sqrt N$. Bochner's identity gives
\[
 \tfrac12\Delta\Phi(G)\ge
 \tfrac13 a^3(\Delta u)^2+a\langle du,d\Delta u\rangle
 +a\,du(\mathrm{Ric}\,\nabla u).
\]
Indeed $|dG|^2\le4G|\nabla^2u|^2$ and $a+2G\Phi''=a^3$.

Multiply by $\zeta v$ and integrate. In \eqref{spatial} discard the
nonnegative shear square. Replace $2k$ by the lower bound $K$ up to
an integrated loss $o(1)$ by \eqref{leak} and the $L^2$ bound for $G$
on the cutoff support. For $\s'+3h\s$ integrate by parts as in
Lemma~\ref{regularity}, now with the extra factor $va$.
The term from $v'$ costs at most
$C\sqrt N\|v'\|_2\|\,|\s|\sqrt G\,\|_2=o(1)$ for fixed $N$,
with norms on a compact interior interval containing the support.
Since $G|\Phi''|\le a/2$ and
$|G'|\le2\sqrt G|du'|+2|B|G$, all other terms cost at most
\[
 C\int_{\operatorname{supp}\zeta\times M}
 (|\s|G+|\s|^2G+|\s|\sqrt G|du'|)\,d\lambda=o(1)
\]
by the same lemma and Cauchy's inequality.

Transfer $\Delta$ on the left to $v$ and multiply by $2s$.
Use $s\Delta v=v-v_{l-1}$ and
\[
 2sa\langle du,d\Delta u\rangle
 =2a\langle du,du-du_{j-1}\rangle
 \ge G-|du_{j-1}|^2-G^2/(2N).
\]
Here $1-a\le G/(2N)$. Also $0\le G-\Phi(G)\le G^2/(4N)$ and
$1-a^3\le3G/(2N)$. Thus replacing $\Phi(G)$ and $aG$ by $G$,
and $a^3$ by one, costs $O_s(N^{-1})$ in the integrals since
$\Delta u$ is bounded and $\int\zeta G^2d\lambda$ is bounded.
The left side becomes $A_{jl}-A_{j,l-1}$ and the gradient term on
the right contributes at least $A_{jl}-A_{j-1,l}$ up to these errors.
Cancel $A_{jl}$, take the sequence limit inferior of the difference
in the claim, and then let $N$ tend to infinity.

Finally smooth $f,w$ on each individual initial slice by local positive
mollifiers and a partition of unity. This preserves the value bounds
and gives convergence in $H^1$ for $f$ and in $L^2$ for $w$.
No uniform pointwise gradient estimate entered the proof. Loss of support
adds at most $C\|w_{\rm smooth}-w\|_{L^2(d\mu)}$ to \eqref{leak}
by contraction. For fixed background and $s$, the energy identity gives
convergence of the smoothed resolvent gradients in spacetime $L^2$.
The resolvent equation gives the same for their Laplacians.
Their squares thus converge in $L^1$, and the weights converge in
measure with a common bound. Choose the approximations at index $n$
so that each integral in the claim and the input norms change by less
than $1/n$. This proves the assertion for the original inputs.
\end{proof}
\subsection{How far smoothing moves the values}
Put $W=\limsup\int w\,d\mu$ and $C=D^2L^3$.
Since $|df|_{g_t}\le D$ almost everywhere and $R$ preserves the slice
integral, we have
\[
 A_{0l}\le D^2\int\zeta w\,d\lambda\le C\int w\,d\mu .
\]
Thus $\limsup A_{0l}\le CW$.
Also $P_{jl}\ge P_{j+l,0}$. Indeed self-adjointness moves $R^l$ from
$w$ to the square. Positivity and preservation of constants give
$R^l(q^2)\ge(R^l q)^2$ by applying $R^l$ to $(q-c)^2$ for all constants
$c$. Now use commutation with $\Delta$.

Apply Lemma~\ref{weighted} at $(1,3)$ and keep the Laplacian term.
Alternatively start at $(1,1)$, keep the curvature term at $(1,1)$
and $(2,1)$, then keep the Laplacian term at $(3,1)$. In this second estimate,
\[
 A_{01}\ge 2Ks A_{11}-o(1)\ge (2Ks)^2 A_{21}-o(1)
 \ge (2Ks)^2\tfrac{2s}{3}P_{31}-o(1).
\]
Since both $P_{13}$ and $P_{31}$ dominate $P_{40}$, we obtain
\[
 \limsup P_{40}\le \frac{3CW}{2s}\min\{1,(2Ks)^{-2}\}.
\]
The second bound makes the change in values integrable at large scales.
Indeed set $U(s)=(R_t^s)^3 f$ and use the norm of $L^2(\zeta w\,d\lambda)$.
At fixed physical time $\partial_s U=3\Delta(R_t^s)^4 f$, so
$\|\partial_s U\|^2=9P_{40}$. Before taking any limit we have
$\|\partial_s U\|\le3\sqrt{C/s}$. To see this, expand on each closed
slice in an orthonormal eigenbasis of $-\Delta$. For eigenvalue $b$
we have $b^2/(1+sb)^8\le b/s$. Sum using $w\le1$ and the unweighted
Dirichlet bound for $f$. The same expansion gives the derivative formula
and $U(s)\to f$ in norm at zero by dominated convergence.

For finite $S>0$ integrate the norm of the derivative from zero to $S$.
The preceding majorant permits reverse Fatou on this finite interval.
Only after taking the limit superior do we extend the bound to infinity:
\begin{equation}\label{move}
 \begin{aligned}
 \limsup\|U(S)-f\|
 &\le 3\sqrt{3CW/2}\int_0^\infty
 \frac{\min\{1,(2Ks)^{-1}\}}{\sqrt s}\,ds
 \\&=6\sqrt{3CW/K}.
 \end{aligned}
\end{equation}
If $w$ is slowly varying, $A_{j1}=A_{j0}+o(1)$ for $j\ge1$ at fixed
$s=S$. This follows from $L^2$ convergence of $Rw-w$ to zero and the
fourth moment in Lemma~\ref{regularity}. Applying Lemma~\ref{weighted}
with $l=1$ successively for $j=1,2,3$ gives
\begin{equation}\label{flatten}
 \limsup\int\zeta w|dU(S)|^2d\lambda\le CW(1+2KS)^{-3}.
\end{equation}

\subsection{Separated pairs in the positive region}
Suppose the limiting parameter law is not a point mass but has a support
point with $k_p>4\kappa$ for some $\kappa>0$. By weak convergence the
initial mass of $\{k_p>4\kappa\}$ exceeds some $a>0$ eventually.
The initial diameters tend to infinity by Section~4.
Choose a fixed radius $r$ with
\[
 r^2>648L^3 C/K .
\]
We construct pairs on which a single Lipschitz function changes by $r$.
Their mass can depend on $r$, but it will occur on both sides of the estimate.

For each $x$, the fraction of $B_{4r}(x)$ where
$|k_p-k_p(x)|\ge\kappa$ tends to zero in mean over $x$, since
$\mathcal E_{4r}(k_p)\to0$. By fixed-radius doubling, any ball of
radius $r/4$ centered within $3r$ of $x$ has mass at least
$c_r v_{11r}(x)$ for some uniform $c_r>0$. Indeed its enlargement to
radius $14r$ contains $B_{11r}(x)$. Discard centers where the exceptional
fraction exceeds $c_r/2$. This costs $o(1)$ mass.

Take a maximal $10r$-separated family $x_i$ of remaining centers with
$k_p>4\kappa$. Compactness makes the family finite. Their $11r$ balls
cover mass at least $a/2$. For each $x_i$ take a point $z_i$ at distance
$3r$, using connectedness and diameter greater than $6r$.
Restrict $\mu$ on each of $B_{r/4}(x_i),B_{r/4}(z_i)$ to $k_p>3\kappa$.
Both balls lie in $B_{4r}(x_i)$, so both restrictions have mass at least
$c_r v_{11r}(x_i)/2$. Scale down the larger to equalize their masses.
Call the measures $\alpha_i,\beta_i$ and their common mass $b_i$.
Put
\[
 w\mu=\sum_i(\alpha_i+\beta_i),\qquad
 \pi=\sum_i b_i^{-1}\alpha_i\otimes\beta_i .
\]
All the small balls are disjoint, so $w\le1$. Pass to a subsequence with
$\int w\,d\mu\to W\ge c_r a/2$. The marginals of $\pi$ sum to $w\mu$.
For any smooth $F$,
\[
 \int |F(x)-F(z)|^2d\pi(x,z)\le (2/c_r)\mathcal E_{4r}(F).
\]
Indeed each pair has distance less than $4r$ and for the first point
$v_{4r}(x)\le v_{11r}(x_i)\le2b_i/c_r$.

Take $f$ to be the distance to the union of the first balls, capped at $r$.
It equals zero and $r$ on the two respective families by the separation
of the centers. Apply \eqref{move} with this $f$ and the weight $w$ above.
For \eqref{flatten} use instead the slowly varying weight $\chi^2$,
where $\chi$ is a smooth function of $k_p$ between zero and one,
zero below $\kappa$ and one above $3\kappa$. In \eqref{flatten} we bound
the mass of $\chi^2$ by one. Only \eqref{move} needs the mass $W$
of the combined pair marginals in the limit.

To apply Lemma~\ref{osc} put $Z=R_0^1\chi$. Then
$\|Z-\chi\|_{L^2(d\mu)}+\|dZ\|_{L^2(g_0,d\mu)}\to0$.
Apply the pair inequality and Lemma~\ref{osc} to $ZU(S)$ on each slice,
then integrate against $\zeta\,dt$. The shear error tends to zero since
$|U(S)|\le r$. The initial gradient squared costs at most
$2r^2|dZ|_{g_0}^2+2Z^2|dU(S)|_{g_0}^2$.
At fixed $S$ we can replace $Z^2$ by $\chi^2$ in the integral by
Lemma~\ref{regularity} and metric comparison. The fourth moment bound
for Lipschitz input follows by the same approximation as in
Lemma~\ref{weighted} and lower semicontinuity. On the pair marginals
we can remove $Z$ from the values at vanishing $L^2$ cost since
$\chi=1$ there. Thus \eqref{flatten} gives
\[
 \limsup\int\zeta|U(S,x)-U(S,z)|^2d\pi(x,z)\,dt
 \le C_{J,r}(1+2KS)^{-3}.
\]
Here the constant does not depend on $S$.

Split $f(x)-f(z)$ at the two smoothed values and bound its square by
three times the sum of the three squares. Integrate against
$\zeta\,d\pi\,dt$. The two endpoint errors together cost at most
$L^3\|U(S)-f\|^2$ before the factor three, since $d\mu\le L^3d\mu_t$.
Take the sequence limit superior and then send $S$ to infinity.
By \eqref{move} we obtain
\[
 r^2W/2\le324L^3 CW/K,
\]
contrary to the choice of $r$. This proves necessity in Theorem~\ref{main}.
\section{Initial data for prescribed proportions}
For a point mass with $k_p>0$ use the round sphere of curvature $k_p$.
Multiplying its metric by $b_p^2$ gives the required dust solution:
\eqref{ode} and its first integral give density $6m/b_p^3>0$ and zero shear.

For the other laws we first work with finitely many states satisfying
$0<2m<H^2$. Fix a closed time interval $[-A,B_+]$ containing zero
in its interior on which all their scale factors stay positive.
We give each state a long region of constant initial data. The transitions
between states of the same sign will occupy a vanishing volume fraction.
We treat opposite signs separately because isotropic hyperbolic data at
$H=0$ have negative density.

\subsection{A repeatable hyperbolic block}
We need a compact connected hyperbolic three-manifold with two congruent
totally geodesic boundary components. Here is a construction.
Expand a regular dodecahedron about the origin of the Klein ball until
its vertices reach the unit sphere. The common interior dihedral angle
varies continuously from the Euclidean limit $\arccos(-1/\sqrt5)$ to
$\pi/3$. For the first value, adjacent unit face normals are adjacent
icosahedral vertices with dot product $1/\sqrt5$. For the second, a
horosphere at an ideal vertex cuts out a Euclidean triangle with three
equal angles by symmetry. Angles converge since we can measure them at
edge midpoints, still inside the ball. Take a compact member with right angles.

Leave one face free. Label copies by eleven bits, one for each other face.
Across each such face identify identical points on copies differing in
the corresponding bit. Independent reflections in the incident perpendicular
faces fill the local orthants exactly once, with a half-space at free faces.
Thus the boundary is smooth and totally geodesic. The cube graph gives
connectedness and bit parity gives an orientation. Exactly the five adjacent
bits can change along the free face, giving $2^6$ congruent boundary components.
To map one component to another, flip the nonadjacent bits on which
their labels differ, in every copy. This permutation respects every
face identification and hence gives an isometry. If the number of flips
is even, also flip one adjacent bit. This preserves the target component
and makes the isometry reverse orientation.
Thus we can pair all but two components by orientation-reversing isometries.
The hyperbolic reflection collars give smooth gluings.

Join copies of the resulting block in a cycle by the same boundary
identification. Write $\gamma$ for the curvature $-1$ metric. On block $j$
use a label $s=j+u$, modulo the number of blocks. Take $u$ equal to inward
distance near the incoming boundary and one minus inward distance near the
outgoing boundary. Interpolate to $1/2$ by smooth collar cutoffs, keeping
$0<u<1$ inside. The labels join smoothly with uniform derivative bounds.
We do not require $ds$ to be nonzero in the interior.

\subsection{Transitions at fixed sign}
Write a constant state as $(c,H)$ with $c=(H^2-2m)^{-1/2}$.
Its metric and mixed expansion tensor are $c^2\gamma$ and $H\mathrm{Id}$.
For $H>0$, separation in the first integral gives the past lifetime
\[
 \frac1H\int_0^1\frac{\sqrt x\,dx}{\sqrt{1-q^2+q^2x}},
 \qquad q=(cH)^{-1}\in(0,1).
\]
The integrand lies between $\sqrt x$ and one. There is no finite future
endpoint since $b_p'$ stays positive and bounded in the future.
For $H<0$ reverse time and use $|H|$.

Any two regular states of one sign can therefore be joined while preserving
strict density and regularity on the slab. Decrease $|H|$ at fixed
$q=1/(c|H|)$ from both ends to a common value $h_*$ with
$2/(3h_*)>\max(A,B_+)$. Join at that value by varying $q$.
The allowed set is open in $(c,H)$. Subdivide this path into pieces
contained in open coordinate rectangles in that set. Within each rectangle
replace the piece by two coordinate segments. Traverse each segment over
$n$ blocks using a fixed smooth step function of the rescaled label,
constant on the first and last quarters. This leaves long constant regions
at every change of direction.

Set $g_0=c^2\gamma$. Where $H$ is constant take $B=H\mathrm{Id}$.
Where $c$ is constant take
\[
 B=H\mathrm{Id}-\gamma^{-1}\nabla^2_\gamma H .
\]
These formulas agree on the constant collars. They give
$\operatorname{div}_{g_0}B=d\tr B$ exactly: at constant scale the
divergence of the raised Hessian is $d\Delta_\gamma H-2dH$ by Ricci
commutation. Here $H$ denotes the prescribed function, not necessarily
the resulting $h=\tr B/3$. Define the density by the scalar constraint
\begin{equation}\label{constraint}
 \rho=\tfrac12\big(\mathrm{Scal}_{g_0}+(\tr B)^2-\tr(B^2)\big).
\end{equation}
For $v=\log c$ the conformal curvature formula gives
$\mathrm{Scal}_{g_0}=c^{-2}(-6-4\Delta_\gamma v-2|dv|_\gamma^2)$.
Each positive-order derivative of $c,H$ is $O(n^{-1})$ in the block charts.
Thus $\rho=3(H^2-c^{-2})+O(n^{-1})$ in every fixed smooth norm.
The leading term has positive minimum on the fixed finite paths.

\subsection{A bridge between signs}
Choose a normal ball inside one block with hyperbolic radius
$\operatorname{arsinh} R$. In the area coordinate $r$ its metric is
$dr^2/(1+r^2)+r^2d\omega^2$, where $d\omega^2$ is the unit sphere metric.
Fix $0<r_0<r_1<r_2<r_3<R$. We replace the centers of two such balls
by one neck with metric $d\ell^2+r(\ell)^2d\omega^2$.
Choose $F=1-\sqrt{r_0/r}$ through $r_2$ and $F=1+r^2$ from $r_3$
onwards. Use a smooth convex combination between them.
Solve $r''=F'(r)/2$ with $r(0)=r_0$, $r'(0)=0$ in the variable $\ell$.
The solution is even, $r''(0)=1/(4r_0)$, and $(r')^2=F(r)$.
It reaches $R$ on each side since $F>0$ beyond its simple zero.

Give $B$ radial eigenvalue $\alpha$ and tangential eigenvalue $\beta$,
where on the respective halves
\[
 \beta=\pm H_*\psi(r),\qquad \alpha=\beta+r\partial_r\beta .
\]
Take $\psi$ smooth nondecreasing from zero to one on $[r_1,r_2]$ and
constant outside. The tensor vanishes near the waist. The radial component
of $\operatorname{div}B-d\tr B$ is
$2[(r'/r)(\alpha-\beta)-\partial_\ell\beta]=0$.
The other components vanish by symmetry. The radial and tangential
sectional curvatures are $-r''/r$ and $(1-(r')^2)/r^2$, respectively.
Hence \eqref{constraint} gives
\[
 \rho=\frac{1-F-rF'}{r^2}+2\alpha\beta+\beta^2 .
\]
Through $r_2$ the numerator is $\sqrt{r_0/r}/2$ and
$\beta\partial_r\beta\ge0$. Beyond $r_2$ choose $H_*>1$ large enough
that $3H_*^2$ exceeds the absolute value of the curvature term everywhere
on $[r_2,R]$. This gives positive density throughout.

Complete the data with two punctured copies of the one-block cycle,
using $B=\pm H_*\mathrm{Id}$ outside. The data agree on an open annulus
$r_3<r<R$. We will evolve this fixed compact completion first, then
rescale it. Only after that will we choose the paths to the two auxiliary
states on the long cycles.
\section{Evolution on fixed compact regions}
The sizes of the cycles will diverge. We need stability only on a fixed
closed manifold at a time. We prove the comparison estimate in dust
coordinates so that solutions agree on overlaps without a change of time.

We use Choquet-Bruhat and Friedrich \cite[Theorem 2.1 and Corollary 2.2]{CBF}
for local existence only. Take spatial dimension three and Sobolev index
$30$. The smooth compact data have all required Sobolev orders, satisfy
both constraints and have strictly positive density. The initial spatial
velocity is zero, in particular strictly subluminal. Use the sign of the
second fundamental form corresponding to $\partial_t g_t=2g_t B$ in our
notation. Time reversal changes $B$ to $-B$ and preserves the constraints.
This gives a classical development on both sides with more derivatives
than needed for the equations below. The geodesic dust flow gives local
product coordinates on a common interval by compactness. In these coordinates
$g_{00}=-1$ and $\partial_t g_{0i}=\partial_i g_{00}/2=0$, so the shift
remains zero.

\subsection{A symmetric system for comparison}
In each initial coordinate chart orthonormalize the coordinate vectors
by Gram--Schmidt. Transport the resulting $e_i$ in parallel along
$e_0=\partial_t$. Write $\nabla_a e_b=\Gamma_{ab}^c e_c$ and
$R_{abcd}=\langle R(e_c,e_d)e_b,e_a\rangle$ for spacetime quantities,
with $R(X,Y)=[\nabla_X,\nabla_Y]-\nabla_{[X,Y]}$.
Track the spatial coordinate components of $e_i$, the connection, $\rho$ and
\[
 E_{ij}=R_{0i0j},\qquad M_{ij}=\tfrac12\epsilon_{ikl}R_{kl0j}.
\]
Here $\epsilon_{123}=1$ in the chosen frame. The spatial curvature block
has contraction $\sum_k R_{kikj}=\rho\delta_{ij}/2+E_{ij}$.
This determines the block: for contraction $D$ the block is
\[
 R_{ijkl}=D_{ik}\delta_{jl}+D_{jl}\delta_{ik}
 -D_{il}\delta_{jk}-D_{jk}\delta_{il}
 -\tfrac12\tr D(\delta_{ik}\delta_{jl}-\delta_{il}\delta_{jk}).
\]
Indeed the right side has that contraction and spans the six-dimensional
space of symmetric forms on spatial two-forms as $D$ varies.
Initially Gauss gives this block and hence $E$, and Codazzi gives $M$.
Thus the initial arrays use at most two derivatives of the metric and
one of the shape tensor.

Since $\Gamma_{0b}^a=0$, the bracket and curvature definitions give
\[
 \partial_t e_i=-\Gamma_{i0}^k e_k,\qquad
 \partial_t\Gamma_{ib}^a=R^a{}_{b0i}-\Gamma_{i0}^k\Gamma_{kb}^a,
 \qquad \partial_t\rho=-\rho\sum_i\Gamma_{i0}^i .
\]
The last equation is mass conservation. Write $\mathcal R$ for spacetime
Ricci. The contracted and uncontracted Bianchi identities give
\begin{align*}
 \nabla^a R_{ai0j}&=\nabla_0\mathcal R_{ij}-\nabla_j\mathcal R_{i0},\\
 \nabla_0 R_{kl0j}&=\nabla_k R_{0l0j}-\nabla_l R_{0k0j}.
\end{align*}
There is no spatial density derivative on the right of the first identity.
The component $\mathcal R_{i0}$ vanishes identically, leaving only connection
terms in its covariant derivative. Also $\mathcal R_{ij}=\rho\delta_{ij}/2$.
Putting $(CZ)_{ij}=\epsilon_{ikl}e_k(Z_{lj})$ gives
\[
 \partial_t E=-CM+F,\qquad \partial_t M=CE+G,
\]
where $F,G$ are polynomials in the arrays. The minus sign comes from
$R_{ki0j}=\epsilon_{kil}M_{lj}$. For each column the off-diagonal
blocks of the spatial symbol are $-\xi\times$ and $\xi\times$, using
components $\xi(e_i)$. Thus the full array $U$ satisfies
\begin{equation}\label{frame}
 \begin{gathered}
 \partial_t U=A^a(U)\partial_a U+Q(U),\\
 A(\xi)=A^a\xi_a=A(\xi)^t,\qquad \|A(\xi)\|\le |\xi|_{g_t} .
 \end{gathered}
\end{equation}
Here $a$ in the principal part indexes spatial coordinates.
The matrices are linear in the frame and $Q$ is polynomial.
We use this system to compare actual solutions. We do not need a
constraint propagation theorem for arbitrary solutions of \eqref{frame}.

\subsection{Agreement inside a band}
Suppose two developments agree initially on the data in $a<s<b$,
with compact closure in a common region of coordinates on the initial
manifold. Choose identical initial frames there. Take $V$ greater than
the supremum of $|ds|_{g_t}$ for both developments. They agree on
$a+V|t|<s<b-V|t|$ throughout their common interval.

Indeed their difference $W$ satisfies \eqref{frame} with principal
matrices of the first solution and a bounded linear term in $W$.
This term includes the matrix difference times first derivatives of
the second solution. For $t\ge0$ weight the squared norm by
\[
 \theta(s-a-Vt)\theta(b-s-Vt),
\]
where $\theta$ is smooth nondecreasing, zero for nonpositive arguments
and positive otherwise. Integrate against a fixed smooth density.
By symmetry and integration by parts, differentiation of the first
factor contributes, apart from the other factor,
\[
 \theta'(s-a-Vt)\big(-V|W|^2-W^t A(ds)W\big)\le0 .
\]
The second gives the opposite flux sign and the same bound. This works
even on the constant parts of $s$. Sum with a finite partition of unity
on the band closure. Frame changes are fixed in time by parallel transport.
They coincide for the two solutions. The connection transformation adds
terms linear in the frame with coefficients from derivatives of the frame
change. Hence local difference norms are uniformly comparable on compact
overlaps. Derivatives of the partition, density and principal coefficients
therefore cost at most a constant times the summed energy. Gronwall gives
zero energy. Equality of the frames gives equality of the metrics.
Reverse time for the other direction. The same argument with a single
factor $\theta(b-s-Vt)$ works inside a coordinate ball with $s=|x|^2$.
\subsection{Smoothness and stability}
\begin{lemma}\label{compactdust}
On a fixed closed manifold let smooth constrained data with normal dust
and positive density converge smoothly to data with a smooth nonnegative-density
development in dust coordinates on a compact time interval containing zero.
In vacuum retain the geodesic normal velocity field.
Eventually the developments exist on that interval and converge smoothly there.
\end{lemma}
\begin{proof}
We give the energy estimates first for smooth solutions and then justify
smoothness at the initial slice. Use a finite atlas with compactly supported
cutoffs $\eta_i$ whose squares sum to one. Let $W_i$ be the difference
of the two arrays in chart $i$, using the limiting solution as reference.
With a fixed smooth background measure define
\[
 X_m^2=\sum_i\sum_{|\alpha|\le m}\|\eta_i\partial^\alpha W_i\|_2^2 .
\]
Let $\delta_m$ bound the differences of the orthogonal frame changes
through order $m+1$ on the overlaps of slightly enlarged compact
neighborhoods of the cutoff supports inside their charts.
These numbers tend to zero by the initial frame construction and parallel
transport. On each cutoff support the unweighted derivative norms through
order $m$ are bounded by $C_m(X_m+\delta_m)$. Indeed split the support
according to which cutoff is largest. That cutoff has a uniform positive
lower bound there. Transform derivatives from its chart. The connection
transformation uses one derivative of the frame change. Terms involving
only reference arrays cost $C_m\delta_m$. For local Sobolev embeddings
use the same argument on slightly enlarged supports, still inside the charts.

While $X_4\le1$ the difference equation gives
\[
 |\partial_t X_4^2|\le C(X_4^2+\delta_4^2).
\]
Indeed after differentiation, symmetry moves the top spatial derivative
onto the matrix, density or cutoff in the energy integral. Each commutator
product has total order at most five and individual orders at most four.
The smaller order is at most two, controlled in supremum by $H^4$ in
dimension three. The matrix difference multiplies a smooth reference
derivative. Every term of the polynomial difference contains a difference
factor. These bounds give the inequality by Cauchy's inequality.
Gronwall improves the assumed bound for close data throughout the interval
of common existence. In particular the frame stays invertible.
No estimate divides by density. For each approximating solution,
$\rho(t,x)=\rho(0,x)\exp(-\int_0^t\tr B(u,x)\,du)$ stays bounded
away from zero since $\tr B$ stays bounded. This lower bound can
depend on the initial data of that solution. It suffices for the restart.

Inductively for $m\ge5$ we have
$|\partial_t X_m^2|\le C_m(1+X_m^2)$, with constants depending on the
preceding bounds. A factor of order $m$ has at most one derivative on
all other factors together. Otherwise for $m\ge6$ all but the largest
order are at most $m-3$, controlled in supremum by $H^{m-1}$.
At $m=5$ the split $3+3$ uses $H^1\subset L^4$ for both factors.
Thus all orders stay uniformly bounded. Interpolation gives convergence
in every spatial norm and \eqref{frame} gives the time derivatives.

To justify smooth local existence, cut off the initial arrays in one chart
and extend by zero to a flat torus. The polynomial system remains symmetric
even where the extended frame degenerates. Project the data and right side
of \eqref{frame} onto Fourier modes of length at most $N$. This gives a
finite system of ordinary differential equations. In the energy identity
the projection drops out by self-adjointness and commutation with derivatives.
With no chart changes, the order-four calculation bounds the absolute
derivative of the squared $H^4$ norm by a fixed polynomial in one plus
that squared norm. Scalar comparison gives a common two-sided interval.
The higher estimates just proved give bounds at every order there.
The equations bound the first time derivatives in each spatial norm.
Finite sets of modes are therefore equicontinuous. The $H^m$ tail above
frequency $D$ costs at most $D^{-1}$ times the $H^{m+1}$ bound.
Diagonal extraction gives convergence in every $C_t H^m$. The same tail
bound applied to the right side permits passage in the integrated equation.
Successive time differentiation gives a smooth solution.

The shrinking ball comparison identifies it with the classical constrained
development near every point where the cutoff is identically one locally.
Here one uses a speed larger than both matrix norms in the normal direction.
A finite cover gives smoothness on a common interval. At any proposed
earlier endpoint of smooth existence the estimates above give smooth
limiting data, since the first time derivatives are bounded in every order.
Recover $g^{-1}=\sum_i e_i\otimes e_i$ and the shape from $\Gamma_{i0}^k$.
The constraints pass to the limit. Restart local existence with these data
and use the limiting frames. All time derivatives agree by \eqref{frame},
so the restart extends the solution. This proves the lemma.
\end{proof}
\subsection{From fixed bands to long cycles}
Fix the paths of one sign in Section~6. Include all constant states in
this compact family. The corresponding Friedmann metrics are
$c^2 b_p(t)^2\gamma$. Choose $V>1$ so that $|ds|_{g_t}\le V-1$ on
all these models. This is possible by the uniform block construction
and the positive minimum of $cb_p$ on the slab. Choose an integer
$P>3+V\max(A,B_+)$.

Use a fixed cycle of $6P$ blocks for comparison. At each integer $j$
of the long cycle, copy $|s-j|<2P$ onto the corresponding band about
zero in the fixed cycle. For large $n$ the constant collars ensure that
at most one scalar $q$, either $c$ or $H$, varies there. Replace it by
\[
 q(j)+\chi(s-j)\big(q(s)-q(j)\big),
\]
where $\chi$ is smooth, one on $[-P,P]$ and supported in $(-2P,2P)$.
Extend by the constant $q(j)$. Recompute the shape and density by the
corresponding constraint formulas of Section~6. On constant bands take
constant data. The resulting data agree exactly with the original ones
on $|s-j|<P$. The scalar deviation is $O(P/n)$ and each positive-order
derivative is $O_P(n^{-1})$ at fixed order. Thus the data approach the
homogeneous data at $j$ smoothly, uniformly in $j$. In particular the
density stays positive.

Lemma~\ref{compactdust} gives existence on the slab and smooth convergence
to the respective models uniformly over these comparisons. Otherwise
choose a failing sequence of centers and extract a convergent subsequence
of their homogeneous parameters. The lemma applies to that limit on
the same fixed cycle. In particular $|ds|_{g_t}<V$ for large $n$.

Use each solution on $|s-j|<1$. At every overlap the common initial
band extends at least $P-1$ in label distance on both sides of each
overlap point. The shrinking band argument therefore identifies the
solutions there throughout the slab. These strips cover the long cycle,
including the seam by periodic identification. This gives a smooth
solution with uniformly vanishing shear as $n\to\infty$. For expanding
paths all principal expansion rates remain positive by compactness and
the strict Friedmann bound. Where the entire comparison band has constant
data, its solution agrees exactly with the homogeneous model by uniqueness.
\subsection{Joining the cycles and setting the proportions}
Let the finite target have weights $w_i>0$ of sum one and states
$(c_i,H_i)$ as in Section~6. Fix a shear tolerance $\eta>0$.
For one sign alone use a single cycle through the states, returning
to the first. For both signs we need two cycles and the bridge.

First evolve the fixed compact completion of the bridge for
$|t|\le\epsilon$. On each side compare it with the homogeneous solution
starting from $(1,\pm H_*)$. By the band argument with label $r$, after
decreasing $\epsilon$ the solutions agree on a smaller open annulus
inside $r_3<r<R$ throughout this interval. Both speeds are bounded on
the fixed collars. Let $S$ bound the shear norm of the compact solution.
With $T=\max(A,B_+)$ take
\[
 L>\max\{T/\epsilon,3TH_*/2,S/\eta\}.
\]
Replace the spatial metric by $L^2g_{t/L}$, the mixed shape by
$B(t/L)/L$ and the density by $\rho(t/L)/L^2$. This is constant
spacetime metric scaling followed by the time change to proper time.
The Ricci tensor with both indices down is unchanged by constant scaling,
as is the dust source after the indicated rescaling of density and
normalization of velocity. The shear norm is now below $\eta$.

The matching states $(L,\pm H_*/L)$ have positive density and lifetime
at least $2L/(3H_*)$ toward the singularity. Now choose the paths on
each cycle through the target states of its sign and this matching state.
Reserve $n$ consecutive blocks at the matching state. For large $n$ every
comparison band meeting the middle block lies inside these constant data.
Thus its annulus agrees exactly with the scaled homogeneous solution
throughout the slab. Cut each cycle and the scaled bridge along corresponding
spheres inside the common open annuli. Keep the exteriors of the cycles
and the interior of the bridge. The metrics and dust fields agree on
spacetime neighborhoods of the cuts. This gives one connected closed
slice and a smooth development with positive density.

For either construction give target $i$ a constant region of
$\lfloor n^2 w_i/c_i^3\rfloor$ whole blocks. If $v$ is the hyperbolic
volume of a block, this region has initial volume $n^2w_i v+O(1)$.
The finitely many transition segments and auxiliary regions cost $O(n)$
in volume. The bridge replacement costs $O(L^3)$ with $L$ already fixed.
Thus the normalized target masses tend to $w_i$ and the remaining mass
tends to zero. The uniform shear estimate on the cycles lets us meet
the tolerance on the whole slab by increasing $n$.

The same choice explains the causal separation in these examples.
On the cycles a causal curve parametrized by $t$ satisfies
$|ds/dt|\le |ds|_{g_t}<V$. Remove a margin of more than
$V(A+B_+)+2$ blocks from both ends of each target region. A causal
curve through a remaining point cannot leave that region during the slab,
even to reach the bridge. The margins and all non-target regions together
have vanishing initial volume fraction. For any remaining dust line,
signals in either direction can reach only blocks within label distance
$V(A+B_+)+1$. For fixed paths this gives a bounded number of blocks,
each of initial volume at most $v\max_i c_i^3$. Total initial volume
grows as $n^2v$. Thus for two independent initial volume samples the
probability of any signal between their lines tends to zero. This statement
concerns only the chosen slab, not the entire causal past.

\subsection{Removing the strict inequalities}
Let $\nu$ be any probability law on $\cP_I\cap\{k_p\le0\}$.
For each integer $j\ge1$ partition this compact set into finitely many
Borel sets of diameter below $1/j$. Move each positive mass to a
representative. For $0<\lambda<1$ the replacement
$(H,m)\mapsto(\lambda H,\lambda^2m)$ gives the scale $b_p(\lambda t)$.
Choose $\lambda$ close enough to one to move the representatives by
less than $1/j$. Each scale now stays positive on $[-a,b]$, even if
the original scale vanished at an endpoint.

Continuous dependence for \eqref{ode} preserves this property under
sufficiently small perturbations. Move each state by less than another
$1/j$ into $0<2m<H^2$. For $H\ne0$ adjust $m$ at fixed $H$.
At the origin take small nonzero $H$ and $m=H^2/4$.
Apply the finite construction on $[-a,b]$ with $\eta=1/j$. Take $n$
large enough that the remaining mass plus the sum of absolute target
mass errors is below $1/j$. Increase $n$ further to put the signal
probability below $1/j$ for this fixed finite construction.
For a continuous test function on $\cP_I$
the error is at most its modulus of continuity at $3/j$ plus its
supremum norm divided by $j$. This proves weak convergence.

On every compact interior slab \eqref{interior} and the shear bound
imply \eqref{small}. In the comparison of Section~2 the forcing
$y|\s|^2/3$ now tends uniformly to zero. Thus $y,y'$ approach the
models with their actual initial parameters uniformly. The equation
$y''=-m/y^2-y|\s|^2/3$ gives the same for $y''$. The first two time
derivatives of $b_p^3$ are continuous jointly in time and parameter
on the compact product. A finite time net therefore gives uniform
convergence of their integrals by weak convergence. This proves the
$C^2_{\loc}$ assertion and completes the proof of Theorem~\ref{main}.
\section{Five volumes and accelerated expansion}
\begin{corollary}\label{five}
Fix $t_j=t_0+jd$ in $I$ for $0\le j\le4$, with $d>0$.
Suppose positive target volumes $W_j$ satisfy
\begin{align*}
 W_0-4W_1+6W_2-4W_3+W_4&>0,\\
 W_0^{1/3}-2W_2^{1/3}+W_4^{1/3}&>0.
\end{align*}
No sequence satisfying \eqref{small} can have $V(t_j)\to W_j$ at all
five times. This applies to normalized volumes of a spatially flat dust
Friedmann solution with $\Lambda>0$ during strict acceleration.
\end{corollary}
\begin{proof}
Pass to a limiting law by Theorem~\ref{main}. For a point mass the
cube root of the limiting volume is concave by \eqref{ode}. This rules
out the second sign. Otherwise all components have $k_p\le0$, and
\[
 (b_p^3)''=9m-6k_p b_p,\qquad (b_p^3)^{(4)}=6k_pm/b_p^2\le0.
\]
Integrating the fourth derivative at $t_0+s_1+\cdots+s_4$ over
$[0,d]^4$ gives the fourth difference. Averaging over $p$ therefore
rules out the first sign. For the flat comparison model the scale
$b=W^{1/3}$ satisfies $(b')^2=2m/b+\Lambda b^2/3$ and
$b''=-m/b^2+\Lambda b/3$. Hence $W''=9m+3\Lambda W$ and
$W^{(4)}=3\Lambda W''>0$. Strict convexity of $b$ gives the other sign.
\end{proof}

This exclusion also holds if the shear integral tends to zero only on
a fixed closed slab inside $I$ containing zero and the samples in its
interior. Apply the theorem to the interior of that slab. The conclusion
does not assert that the cube root of the volume must decelerate.
\subsection{Why the ages matter}

Suppose almost every Friedmann component expands from zero scale at
the same finite time. Then the limiting volume scale
$A=(\int b_p^3\,d\nu)^{1/3}$ cannot accelerate. For a point law
this follows from \eqref{ode}. Otherwise $k_p\le0$ almost surely.
Write $s$ for time since the common zero. We claim that
\[
 s^2 A''/A\le -2(1-sA'/A)^2.
\]
For one component write $b=b_p$, $v=b'$ and $u=\sqrt{m/(2b)}$.
Then $v^2=4u^2-k_p$, so $v\ge2u$. Concavity gives $sv\le b$.
For the reverse estimate, differentiate with respect to $s$:
\[
 1-\frac{d}{ds}\frac{b}{v+u}
 =\frac{u(v-2u)}{2(v+u)^2}\ge0.
\]
Indeed $bv'=-2u^2$ and $bu'=-uv/2$. Since $v$ is positive and
nonincreasing, $b/(v+u)$ tends to zero at the common zero.
Thus $b/(v+u)\le s$, and $D=1-sv/b$ satisfies $0\le D\le su/b$.

Take expectations with the current weights $b_p^3\,d\nu/A^3$.
Differentiating $A^3$ twice gives
\[
 s^2 A''/A=-\mathbb E[s^2m/b^3]+2\operatorname{Var}(D)
 \le -2(\mathbb E D)^2.
\]
This proves the claim since $\mathbb E D=1-sA'/A$.
The expanding mixtures below do not have a common age.

\subsection{Long but not eternal acceleration}
Write $A=V^{1/3}$ and $q=-AA''/(A')^2$ when $A'>0$.
Goel asks the following question \cite[p.~16]{Goel}.
\begin{quote}
\raggedright
\textbf{Open Question 6.1 (Maximum Cosmological Lifetime of $\Lambda=0$
WEC-Compliant Global Acceleration).} What is the supremum of the
$e$-folding duration $\Delta N=\ln(a_\Sigma(t_2)/a_\Sigma(t_1))$ over
which a smooth, globally hyperbolic, weak-energy-condition-compliant
($\rho\ge0$) irrotational dust spacetime with $\Lambda=0$ on a closed
3-manifold can sustain $q_\Sigma(t)<0$ before $a_\Sigma^{-6}$ dilution,
spontaneous TT-shear ($\sigma^{\mathrm{TT}}$) production, or shell-crossing
caustics restore deceleration?
\end{quote}
The supremum is infinite. Here $a_\Sigma$ agrees with $A$ up to a
constant factor, so $q_\Sigma=q$. The question permits vacuum solutions.
In fact, the slicing of a flat spacetime in Section~\ref{flatref} answers the question
without the classification. Its volume grows like $t^3$ and its cube
root has positive second derivative for all sufficiently large $t$.
Thus one vacuum solution suffices. For any prescribed finite duration,
we perturb to positive density in Section~\ref{addingdust}. Cauchy
stability preserves strict acceleration on the chosen compact interval.
The solution then depends on the duration. The classification gives
additional control of the initial state and the gain in expansion speed.

\begin{corollary}\label{long}
Given positive $N,L,Q,\Omega_*,\epsilon$, there is a smooth positive-density
solution regular on a neighborhood of $[0,T]$ for some $T>0$ with
\begin{gather*}
 B>0,\quad y''<0,\quad |\s|/h<\epsilon,\quad A'>0,\quad A''>0
 \qquad (0\le t\le T),\\
 \log(A(T)/A(0))>N,\qquad \log(A'(T)/A'(0))>L,\\
 q(0)<-Q,\qquad
 \left|\frac{\int\rho(0)\,d\mu}{3A'(0)^2}-\Omega_*\right|<\epsilon .
\end{gather*}
But in a single solution regular in dust coordinates for all $t\ge0$
with positive initial density almost everywhere, $A'>0$ and $A''\ge0$
cannot hold on a final half-line.
\end{corollary}
\begin{proof}
Give a small initial fraction $w$ a fast expansion rate and the rest
a slow one. Take the two parameters
\[
 p_1=(1,\Omega_*w/2),\qquad p_2=(w^2,w^4/4),
 \qquad A_*^3=w b_1^3+(1-w)b_2^3,
\]
where $b_i=b_{p_i}$. Fix $C_0$ with $(1+C_0^3)^{1/3}>e^N$ and put
$T=C_0w^{-1/3}$. For small $w$ both states have negative curvature.
On $[0,T]$ the first integrals and concavity give
\[
 \sqrt{1-\Omega_*w}\le b_1'\le1,\qquad
 0<b_2'\le w^2,\qquad 1\le b_2\le1+C_0w^{5/3} .
\]
Twice differentiating the volume gives
\[
 A_*^2 A_*''=
 \frac{2w(1-w)b_1 b_2}{A_*^3}(b_1'b_2-b_2'b_1)^2
 -w m_1-(1-w)m_2 .
\]
The difference inside the square tends uniformly to one, since
$w^2(1+T)\to0$. The denominator stays bounded and $b_1\ge(1+t)/2$.
Thus the positive term is at least $c w(1+t)$ and the loss is $O(w^2)$.

At zero $A_*'\sim w$ and $A_*''\sim2w$, so $q_*(0)\to-\infty$ and
$2(wm_1+(1-w)m_2)/A_*'(0)^2\to\Omega_*$. At $T$ we have
$w^{1/3}b_1(T)\to C_0$ and $b_2(T)\to1$. Hence
\[
 A_*(T)\to(1+C_0^3)^{1/3},\qquad
 A_*'(T)\sim C_0^2w^{1/3}(1+C_0^3)^{-2/3},
\]
using $A_*^2 A_*'=w b_1^2 b_1'+(1-w)b_2^2 b_2'$.
Both logarithmic inequalities follow for small enough $w$.

Fix such a $w$ before applying the one-sign construction on a slightly
larger slab. It gives $C^2$ convergence of $A$ and convergence of the
initial mean density. Along the fixed expanding paths the homogeneous
rates have a positive minimum. The band comparisons therefore give
$B>0$ and the required relative shear bound. Positive density gives
$y''<0$. All the strict inequalities persist for sufficiently long cycles.
The open slab is globally hyperbolic. Indeed, a causal curve parametrized
by $t$ has bounded spatial speed on each compact time interval.
Thus an interior time endpoint gives a spatial limit and allows extension.
Every inextendible causal curve therefore meets each slice exactly once.

For the last assertion, positivity and concavity on the whole future
imply $y'\ge0$. Put $v=\lim_{t\to\infty}y'$. Then $y/t\to v$ and
$y\le1+Ct$ by compactness of the initial slice. Dominated convergence
gives $A/t\to\|v\|_{L^3(d\mu)}$. Eventual convex increase forces this
limit to be positive. But
\[
 (y-ty')'=-ty''\ge tm/(1+Ct)^2,
 \qquad A-tA'=\int (y/A)^2(y-ty')\,d\mu .
\]
The first quantity $y-ty'$ starts at one and tends to infinity wherever
$m>0$. On the positive-measure set where $v>0$, the ratio $y/A$ has
a positive limit. Fatou's lemma gives $A-tA'\to\infty$, contradicting
$(A-tA')'=-tA''\le0$ on the final half-line.
\end{proof}

\begin{proposition}
On a compact interval with $A'>0$ and $q\le-\delta<0$, the number
of e-folds is at most $\log(\delta)/(\delta-1)$, with value one at $\delta=1$.
\end{proposition}
\begin{proof}
Measure time from the start of the interval.
Concavity gives $ty'\le y-y(0)\le y$. Multiplying by $y^2$ and integrating
gives $tA^2A'\le A^3$, hence $0\le u=tA'/A\le1$. If $q\le-\delta<0$, then
\[
 \frac{du}{d\log A}=1-(1+q)u\ge1+(\delta-1)u .
\]
Thus the increase in $\log A$ is at most
$\int_0^1[1+(\delta-1)u]^{-1}du=\log(\delta)/(\delta-1)$,
with value one at $\delta=1$.
\end{proof}
\section{Acceleration in a future complete spacetime}

We now separate the choice of the accelerating interval from control
of the distant future. We first change the slicing of Milne spacetime.
We then add a small positive density. The size of this perturbation
depends on the entire interval and on the manifold.

\begin{theorem}\label{future}
Fix a closed orientable hyperbolic three-manifold and $N,\epsilon>0$.
There is a smooth irrotational dust solution with $\rho>0$ and
$\Lambda=0$ on this manifold with a global future dust proper-time
foliation. It is future timelike and null geodesically complete.
On some $[0,T]$ it satisfies
\[
 B>0,\quad |\s|/h<\epsilon,\quad A'>0,\quad A''>0,
 \qquad \log(A(T)/A(0))>N .
\]
The initial data can be arbitrarily close to Milne data in any fixed
$C^r$ norm.

In a second family we allow the manifold to vary and drop the
closeness to Milne data. For any $L,Q>0$ we retain completeness,
the global foliation and the displayed inequalities, and also obtain
$\log(A'(T)/A'(0))>L$ and $q(0)<-Q$.
Neither assertion prescribes the initial matter fraction.
\end{theorem}

\subsection{A flat reference solution}\label{flatref}
Let $\gamma$ have sectional curvature $-1$. Choose a smooth $f>0$ with
$S=f\,\mathrm{Id}-\nabla^\gamma\!\operatorname{grad}_\gamma f>0$.
Put $S_t=S+t\,\mathrm{Id}$. The vacuum metric and expansion are
\begin{equation}\label{flat}
 -dt^2+\gamma(S_t\,\cdot,S_t\,\cdot),\qquad B_t=S_t^{-1},\quad t\ge0.
\end{equation}
Indeed, on the unit future hyperboloid in Minkowski space the map
\[
 (t,x)\longmapsto (t+f(x))x-\operatorname{grad}_\gamma f(x)
\]
has time derivative $x$ and spatial derivative $S_t$. The normal part
$df(X)x$ of the ambient derivative of the gradient cancels the same
term from the first summand. This gives a local isometry and the
formula for $B_t$. For $f=1$ these are the usual Milne slices.
For general $f$, at sufficiently large $t$ the image lies in the
future cone. Its radial projection to the unit hyperboloid descends
to a map on the quotient that tends smoothly to the identity.
It is thus a diffeomorphism for large $t$. The radial coordinate
divided by $t$ tends smoothly to one, with a smooth expansion in $1/t$.
At fixed radial direction its derivative before division tends to one
by the same expansion and smooth inversion. Thus the slices cover a
Milne end without overlap.

This is the support function construction of Fillastre
\cite[Eq.~(7)]{Fillastre} with support function $-f-t$.
Convexity of the cube root of the induced volume follows from
Fillastre's reversed Alexandrov--Fenchel inequality. Here is the link.
Put $u=-1$, $h=-f-t$ and let $C$ be his mixed covolume.
Both functions satisfy the strict convexity condition of
\cite[Lemma~3.2]{Fillastre} since their radius operators are $I$ and $S_t>0$.
By \cite[Lemma~3.9(v)]{Fillastre}, the volume divided by $\vol_\gamma M$ is
\[
 P(t)=\frac{\int_M\det S_t\,d\vol_\gamma}{\vol_\gamma M}
     =\frac{4C(u,h,h,h)}{\vol_\gamma M}.
\]
At each time, $\langle x,y\rangle=4C(x,y,u,h)/\vol_\gamma M$
is an inner product by \cite[Theorem~3.11]{Fillastre}.
Since $h'=u$, symmetry and multilinearity give
\[
 P=\langle h,h\rangle,\qquad P'/3=\langle u,h\rangle,\qquad
 P''/6=\langle u,u\rangle .
\]
Choose any smooth nonconstant $f$ sufficiently close to one in $C^2$.
Then $S>0$ and $h,u$ are linearly independent. Strict Cauchy--Schwarz
gives $PP''/6>(P'/3)^2$, hence $(P^{1/3})''>0$ for every $t\ge0$.
The eigenvalues of $B_t$ are $t^{-1}+O(t^{-2})$, so the relative
shear tends uniformly to zero. Start at such a late time $t_*$ and
divide lengths and times by $1+t_*$. This replaces $S$ by
$(S+t_*\mathrm{Id})/(1+t_*)$, arbitrarily close to the identity in
each fixed smooth norm. Since $P$ grows without bound, a finite
interval from this new origin gives all the strict inequalities in
the fixed-manifold assertion.

For the other assertion, use the cyclic blocks of Section~6.
Fix $w$ as in Corollary~\ref{long}, now setting both masses to zero.
Take $f=1,w^{-2}$ on two runs of blocks with counts asymptotically
proportional to $w,(1-w)w^6$. Interpolate in the block label $s$ by
fixed smooth cutoffs stretched over runs whose lengths tend to infinity
but are negligible compared with either constant run. All positive
order derivatives tend uniformly to zero for fixed $w$. Thus $S>0$ and
the eigenvalues of $S_t$ differ uniformly from $t+f$ by $o(1)$.
This gives the shear bound. Each constant block contributes its
common hyperbolic volume times $(t+f)^3$, so
\[
 P(t)/P(0)\longrightarrow w(1+t)^3+(1-w)(1+w^2t)^3
\]
with all derivatives on compact intervals. The estimates for $N,L,Q$
in Corollary~\ref{long} still hold: the negative mass term vanishes
and the endpoint equivalents are unchanged. Fix a finite cycle with
all the strict margins.

\subsection{Adding dust}\label{addingdust}
Keep the initial metric and add $\eta\,\mathrm{Id}$ to $B_0$ for a
constant $\eta>0$. The momentum constraint does not change and
\eqref{constraint} gives $\rho_\eta=2\eta\tr B_0+3\eta^2>0$.
On every fixed compact reference slab the solutions tend smoothly
to \eqref{flat} as $\eta\downarrow0$. Indeed, retain the normal velocity
in the vacuum solution. It is geodesic, the density transport equation
holds, and \eqref{frame} remains regular at zero density. Thus
Lemma~\ref{compactdust} applies with this vacuum reference. In particular the
volume converges in $C^2$, so all strict requirements persist. We can
extend the comparison to any fixed later Milne slice and a collar
around it before choosing $\eta$.
\subsection{Fitting a constant mean curvature collar}
We use the Milne stability result of Fajman, Ofner and Wyatt
\cite[Theorems 1.2 and 4.1, Section~10]{FOW}. Their time slices have
constant mean curvature (CMC), unlike our initial slice. We must also
control the velocity relative to these new slices, even near vacuum.

Take $t=Ds$ and divide the spacetime metric by $D^2$. The unit velocity
becomes $D$ times the old one and the density becomes $D^2\rho$.
On a fixed collar of $s=1$ the reference metric is
\[
 -ds^2+\gamma((s\,\mathrm{Id}+S/D)\,\cdot,(s\,\mathrm{Id}+S/D)\,\cdot).
\]
Choose $D$ large enough to put this collar beyond the chosen interval
and to approximate Milne there. Then choose $\eta$ small for this
fixed $D$. This gives arbitrary $C^{20}$ closeness to Milne with
velocity $\partial_s$ and zero density. The constant conversion of
density between Einstein equation conventions does not affect smallness.

For $a$ near one solve for a graph of normal expansion $3/a$.
At unit Milne the linearization at $s=1$ is $\Delta_\gamma-3$:
the normal varies by the gradient of the graph variation and the
constant slices have expansion $3/s$. Next solve the harmonic map
equation from the induced metric to $9\gamma$ near the identity.
The linearization at the identity for domain metric $\gamma$ is the
rough Laplacian plus Ricci, namely $\Delta_\gamma-2$ on vector fields.
Both elliptic operators are invertible by their negative quadratic
forms and self-adjointness.

Apply the implicit function theorem to the graph in $C^{14,\beta}$
and the map in $C^{12,\beta}$, with outputs two orders lower and
$0<\beta<1$. Each equation uses at most one derivative of its input
metric. The ambient bounds thus allow differentiation in $a$ as well.
On a smaller closed interval the graphs approach $s=a$ with
$a$-derivative approaching one. The maps approach the identity with
$a$-derivative approaching zero. They are diffeomorphisms by local
invertibility and degree one. Elliptic regularity gives smooth solutions.
The graphs foliate a collar and are Cauchy in the surrounding slab:
their defining functions have timelike gradient and opposite signs at
the slab ends.

Use $\tau=-3/a$ and the harmonic labels on each leaf. Inverting the
maps costs at most one derivative for the parameter derivative, by
differentiating the inverse identity. The embedding and its first
parameter derivative therefore converge through ten spatial derivatives.
The metric, lapse, shift and velocity use only first derivatives of
this embedding, and the second form uses two spatial derivatives.
At $\tau=-3$ the rescaled metric, lapse and shift of \cite{FOW}
approach $9\gamma,3,0$ in $H^7$. The trace-free form and spatial
velocity approach zero in $H^6$ and the density in $H^5$.
The induced data satisfy the constraints on the fixed closed orientable
manifold, and $\mathrm{Ric}(9\gamma)=-(2/9)(9\gamma)$.
We impose smallness at odd order seven for the estimates of
\cite[Remark 3.10 and Definition 3.11]{FOW}, not just at order six.

The collar uses exactly the gauge of \cite[Theorem 4.1]{FOW}.
The lapse is unique by the trace equation, whose potential is the
squared norm of the second form plus $\mathrm{Ric}(n,n)$ for unit
future normal $n$, hence at least $\tau^2/3$. Differentiating the
harmonic condition determines the shift by the still invertible
harmonic map linearization. Thus local uniqueness in that gauge
identifies the collar with the stable solution on an open overlap.

\subsection{Completeness and the dust clocks}
Keep the constant rescaling for now. Put $r=-3/\tau$, let $G$ be
the slice metric and write $g=\tau^2G$. In the notation of
\cite[Section~2]{FOW}, $N$ is $\tau^2$ times the lapse for $\tau$,
and $\Sigma$ is $\tau$ times the trace-free covariant second form
with the opposite sign convention to ours. The lapse $\alpha$ for
$r$ and the normal expansion endomorphism $K$ are therefore
\[
 \alpha=N/3,\qquad K=r^{-1}(\mathrm{Id}+3g^{-1}\Sigma).
\]
To fix the matter sign, the trace equation for the lapse $N/\tau^2$
gives
\[
 (\Delta_g-1/3)N=N\bigl(|\Sigma|_g^2+\tau^{-2}\mathrm{Ric}(n,n)\bigr)-1.
\]
In the units and notation of \cite[Definition~2.6]{FOW}, the matter
term inside the parentheses is $-\tau\eta$. Indeed, for dust velocity
$U$ and physical density $\widetilde\rho$ in those units,
$\mathrm{Ric}(n,n)=\widetilde\rho(2\langle U,n\rangle^2-1)=|\tau|^3\eta$.
Thus the potential contains $|\Sigma|_g^2-\tau\eta$ as on page~11
of \cite{FOW}, not $|\Sigma|_g^2+\tau\eta$ as on page~38.
Here is why this does not change the lapse bound we need from
their Lemma~7.1.
Set $w=N/3-1$ and $F=|\Sigma|_g^2-\tau\eta$. Then
$(\Delta_g-1/3)w=(1+w)F$. At order seven, elliptic regularity
and multiplication give
\[
 \|w\|_{H^7}\le C(1+\|w\|_{H^7})
 \bigl(\|\Sigma\|_{H^5}^2+|\tau|\,\|\eta\|_{H^5}\bigr).
\]
Indeed $H^5$ is an algebra.
The elliptic constant is uniform by absorbing the small $H^7$
metric perturbation of $9\gamma$ into the fixed inverse estimate.
Under their smallness assumptions and Lemma~4.4 the last factor
is small, so we absorb the term containing $\|w\|_{H^7}$.

Proposition~7.3 of \cite{FOW} uses the sign in (2.7b) when
differentiating the equation. Lemmas~7.1 and 7.2 estimate norms.
They do not require a favorable sign for the matter term.
In their logarithmic time $T$, $e^{-T}$ is a constant times $1/r$.
Lemma~4.4 and page~61 give $|\tau|\,\|\eta\|_{H^5}=O(1/r)$.
The geometric estimate on page~62 with $\lambda=3/4$ on page~64
gives $\|\Sigma\|_{H^5}^2=O(r^{-3/2})$.
Thus the preceding elliptic estimate gives the same lapse decay
as the direct bound on page~61.

By the closing estimates of \cite[Section~10, pp.~61--62]{FOW},
$g$ stays close to $9\gamma$ in $H^7$, $\Sigma$ stays small in $H^6$,
and $\|N/3-1\|_{H^7}\le C/r$ since logarithmic time differs from
$\log r$ by a constant. Thus $K>0$, $\alpha$ stays bounded above and
away from zero, and Sobolev embedding gives
\[
 |d\alpha|_G=r^{-1}|dN|_g\le C/r^2 .
\]

For a future causal affine geodesic with tangent $Z=En+Y$, $Y$ spatial,
we have $|Y|_G\le E$ and $dr/d\lambda=E/\alpha$ in affine parameter
$\lambda$. Differentiate $E=-\langle Z,n\rangle$ and use
$\nabla_n n=\operatorname{grad}_G\log\alpha$ to obtain
\[
 \frac{dE}{d\lambda}=-G(KY,Y)-E\,d\log\alpha(Y),\qquad
 \frac{d\log E}{dr}\le |d\alpha|_G .
\]
Hence $E$ stays bounded above. On compact bands the absolute logarithmic
derivative is bounded as well, by $\alpha|K|_G+|d\alpha|_G$.
This also applies on the earlier smooth slab using its own time.
Compactness and the geodesic equation thus exclude a finite affine
endpoint at bounded time. Reaching infinite $r$ requires infinite
affine length since $d\lambda/dr=\alpha/E$ is bounded below.

For the dust the upper energy bound is uniform by compactness at the
join. On compact CMC bands the spatial flow in $r$ is invertible by
backward integration. Every line crosses the joining graph once.
Keep its elapsed proper time from the original slice, without resetting
the clocks on the graph. Its derivative in $r$ is $\alpha/E$, uniformly
positive. Thus proper time covers the whole future and each bounded
proper-time band lies in a bounded coordinate range. For a label vector
$J$ at fixed proper time and unit dust velocity $U$, $[U,J]=0$ gives
$U\langle U,J\rangle=J\langle U,U\rangle/2=0$. Initial orthogonality
therefore gives synchronous coordinates. Compact bands give the Cauchy
property as in Corollary~\ref{long}. Density stays positive by transport.

\subsection{Smoothness in these coordinates}
We explain why one fixed smallness threshold suffices. On each compact
CMC band the classical regularity of \cite[Theorem 4.1]{FOW} gives,
even using only order six, four continuous spatial derivatives of the
metric, lapse and shift, three of the second form and velocity, and two
of density. The connection has two spatial derivatives by the time
regularity there. Gauss and Codazzi give two spatial derivatives of
curvature with at most one normal index. Contraction and Einstein's
equation give the rest. Differential Bianchi gives the time derivative
for a spatial first pair. Contracted Bianchi gives the other time
derivatives since transport and the geodesic equation give first
derivatives of Ricci. These identities hold first in distributions
and have continuous right sides.

In CMC time the spatial flow and elapsed proper time solve ordinary
differential equations with right sides $U^i/U^0$ and $1/U^0$.
They are $C^1$ with two continuous spatial derivatives. Differentiating
in labels twice and in time gives a $C^2$ coordinate change with
$C^2$ inverse. Parallel frames have two label derivatives as well.
For a parallel frame vector $F$, flow tangent $W$ in CMC time and
label variation $J$ at fixed CMC time,
\[
 \nabla_W\nabla_J F=R(W,J)F .
\]
Indeed one can differentiate the transport equation in labels.
The commutator uses time derivatives only of connection symbols with
a spatial lower index, available from curvature and spatial derivatives
of the connection. Thus $\nabla_J F$ is $C^1$. Changing to fixed proper
time adds a multiple of $W$ to $J$, which does not affect this derivative
or the spatial frame pairings. Inverting the matrix of those pairings
gives the spatial frame coefficients. Hence the arrays of \eqref{frame}
are $C^1$ and satisfy that system by the same variation and Bianchi
identities.

If smoothness stopped at finite proper time, these classical bounds
would hold on a closed band across that time. We first explain how
the $C^1$ bound controls the first four spatial energy estimates of
Section~7 without assuming a small difference from a smooth solution.
Use the arrays themselves in place of differences. The frame changes
are fixed and smooth. Through order two, each product after the principal
integration by parts has at most one factor above order one.
At order three the extra split is $2+2$. For a compactly supported
chart component $v$, integration by parts in one Hessian factor gives
\[
 \int |D^2v|^4\le C\|Dv\|_\infty\|D^3v\|_2\|D^2v\|_4^2 .
\]
Apply this with cutoffs equal to one on the energy supports. Thus the
$L^2$ norm of the product grows at most linearly in the order-three norm.
At order four use the resulting $H^3$ bound for the order-two factor
in $L^6$ and the $H^4$ norm for the order-three factor in $L^3$.
In each case the squared energy has derivative bounded above by a
constant times one plus itself. Gronwall and the higher estimates of
Section~7 now bound every spatial Sobolev norm up to the endpoint.
The equations bound the time derivative
in each order from the next spatial order. Thus the classical endpoint
arrays equal smooth spatial limits. Restart the local smooth frame
system with these arrays on each coordinate ball. Shrinking-ball
uniqueness against the classical solution applies in both time
directions. A finite subcover gives smoothness across the endpoint,
a contradiction. Undoing the constant scaling proves
Theorem~\ref{future}.
\section*{Acknowledgments}
This work was produced with material assistance from Beyond, a research
system operated by Nth Research Collective. Beyond assisted with the
literature search, the development and checking of the proofs and the
text. The author accepts full responsibility for all mathematical
claims and proofs.

\end{document}